\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=27mm,left=28mm,right=28mm,
            headheight=15pt,headsep=8mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{hyperref}

\definecolor{ink}{HTML}{182F47}
\definecolor{muted}{HTML}{44586B}
\definecolor{navy}{HTML}{184967}
\hypersetup{
  pdftitle={Local Discrepancy and Divergent Interval Moments in the Classical Kolakoski Sequence},
  pdfauthor={Chunqing Liu and Chuyu Liu},
  pdfsubject={Local discrepancy and interval moments for the classical Kolakoski sequence.},
  pdfkeywords={Kolakoski sequence, local discrepancy, run-length encoding, lower density, logarithmic interval moments},
  colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
  bookmarksnumbered=true,pdfdisplaydoctitle=true
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}

\title{Local Discrepancy and Divergent Interval Moments in the Classical Kolakoski Sequence}
\author{Chunqing Liu and Chuyu Liu}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup
  \centering
  {\fontsize{17}{21}\selectfont\bfseries\color{ink}
    Local Discrepancy and Divergent Interval Moments\\
    in the Classical Kolakoski Sequence\par}
  \vspace{10pt}
  {\large\@author\par}
  \vspace{14pt}
  \endgroup
}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
For the classical Kolakoski sequence \(K=122112122\ldots\), let \(D(n)\)
be the excess of ones over twos in its first \(n\) letters. We prove that
every threshold is exceeded by some interval of uniformly bounded length
at a set of starting positions of positive lower density. This gives
uniform obstructions to bounded-distance matchings of opposite letters.
We also prove divergence of the rectangular interval averages of
\(\log(2+|D(i+\ell)-D(i)|)\), taking the upper limit over starting
positions before the full limit over the range of lengths. The same
divergence follows for every real power \(p>0\), including average
absolute discrepancy. A hypothetical logarithmic bound produces an
invariant law from genuine prefixes and an integer coboundary with
integrable logarithm. Corrected finite grids preserve the full decorated
law without a first-moment assumption. Local prediction and a weighted
finite count contradict the number of distinguishable displacements.
Both main theorems and their corollaries have complete Lean~4.36.0 proofs
on the same constructed word.
\end{abstract}

\begingroup\small
\par
\endgroup

\section{Introduction and main results}
\label{sec:intro}

The classical Kolakoski sequence starts with \(1\) and is its own
run-length encoding. It begins \(1\,|\,22\,|\,11\,|\,2\,|\,1\,|\,22\,|\,1\,|\,22\,|\,11\,|\,2\,|\,\cdots\),
where the bars separate maximal runs. Index the letters \(K_j\) by
\(j\in\mathbb N=\{0,1,\ldots\}\). Set
\[
 D(n)=\sum_{j=0}^{n-1}(3-2K_j),\qquad E(n)=-D(n).
\]
Thus \(D(i+\ell)-D(i)\) is the number of ones minus the number of
twos in the half-open interval \([i,i+\ell)\). The classical density
question asks whether \(D(n)/n\to0\). Here we study the size of
unnormalized interval discrepancies and the frequency with which
large values occur. Neither result settles the density question.

\begin{theorem}[Local discrepancy]\label{thm:local}
For each real \(M>0\), some integer \(L\geq1\) satisfies
\begin{equation}\label{eq:intro-local}
 \liminf_{N\to\infty}\frac1N
 \#\left\{0\leq i<N\ \middle|\
       \max_{1\leq\ell\leq L}|D(i+\ell)-D(i)|>M\right\}>0.
\end{equation}
\end{theorem}

\begin{theorem}[Logarithmic interval moments]\label{thm:om}
With natural logarithms,
\begin{equation}\label{eq:intro-moment}
 \lim_{L\to\infty}\ \limsup_{N\to\infty}
 \frac1{LN}\sum_{\ell=1}^{L}\sum_{i=0}^{N-1}
 \log\bigl(2+|D(i+\ell)-D(i)|\bigr)=+\infty.
\end{equation}
\end{theorem}
Corollary~\ref{cor:lg-powers} gives the same statement for
\(G(u)=u^p\), for every real \(p>0\). In particular,
\begin{equation}\label{eq:intro-first}
 \lim_{L\to\infty}\ \limsup_{N\to\infty}
 \frac1{LN}\sum_{\ell=1}^{L}\sum_{i=0}^{N-1}
 |D(i+\ell)-D(i)|=+\infty.
\end{equation}

In Theorem~\ref{thm:local} the witnessing length \(\ell\) may depend on
\(i\). The proof gives an explicit \(L\) and an explicit positive
lower bound, which Corollary~\ref{cor:pairing} applies to partial
matchings of the two letters.

In Theorem~\ref{thm:om} the inner upper limit is finite for each fixed
\(L\). The outer limit runs over all sufficiently large positive integers.
Every interval uses the actual infinite continuation; no terminal intervals
are omitted. No inner lower-limit version or critical moment is asserted.

\subsection{Obstacles, mechanisms, and proofs}
\label{subsec:intro-clock}

Let \(T(n)=\sum_{j<n}K_j\), the boundary preceding run \(n\).
The identity \(2T(n)=3n+E(n)\) relates the run index to a position
in the sequence. A position \(x\) lies in a unique run with index
\(A(x)\). Its offset \(r(x)=x-T(A(x))\) is either \(0\) or \(1\).
For \(x_k=A^k(x)\) we have
\begin{equation}\label{eq:intro-clock}
 2x_{k-1}=3x_k+E(x_k)+2r(x_{k-1}).
\end{equation}
If two positions have equal offsets and equal values of \(E\) at
the corresponding ancestors for \(h\) levels, subtraction gives
\(2^h(x-y)=3^h(x_h-y_h)\). Thus they coincide modulo \(3^h\).
Within a block of \(3^h\) consecutive positions this determines the
position itself. The offsets alone give only \(2^h\) possibilities.

The remaining information is constrained by the alternating run
symbols. Since \(E(n)\equiv n\bmod 2\), recovering \(E\) at a single
ancestor determines the phase needed to expand its neighbourhood.
This lets us pass a short word down the levels. The two proofs differ
in how they recover the missing integers.

For Theorem~\ref{thm:local}, nested local minima cannot change often
under a uniform oscillation bound. Common minima make most corrections
unnecessary, and a finite multiscale count contradicts the distinct clock
records. The proof and its two matching consequences are retained below.

For logarithmic moments the obstacle is the change of law when a uniformly
sampled position is replaced by an ancestor. A finite logarithmic moment
does not supply the accumulated descendant-weight estimate used in the
earlier \(u\log^2(2+u)\) proof. We use a new mechanism. Genuine prefix
laws produce a shift and run-derivative invariant law with an integer
transfer whose logarithm is integrable. Signed corrections recenter the
finite grids so that every query has the same raw law. The difference of
two boundary sums is a bounded coboundary even when its transfer has no
first moment. This proves preservation of the full law, including frozen
directions. A fixed local predictor, actual-factor complexity and a finite
weighted count then contradict the required displacements.

\section{Related work}
\label{sec:related}

Hammam studies the signed prefix discrepancy and the iterates of the
run boundary map~\cite[Sections~2--3]{Hammam2018}. In our notation his
discrepancy is \(E=-D\). The first identity of his Proposition~1 reads
\(E(T(n))=\sum_{j=0}^{n-1}(-1)^{j+1}K_j\). His Proposition~5 relates
a limiting letter density to counts at even and odd positions. Our
statistics concern differences of prefix sums over intervals with
varying starting positions.

Della Corte distinguishes the expansion of an abstract word from the
expansion of a specified occurrence in \(K\)~\cite[Definition~4 and
Remark~1]{DellaCorte2021}. The latter depends on the parity of the
preceding prefix length. He proves that recurrence implies reversal
invariance and gives sufficient conditions for letter density
\(1/2\)~\cite[Theorems~18 and~23]{DellaCorte2021}. In arXiv
version~7 these are Definition~2, Remark~1 and Theorems~3 and~5.
We use the phases of actual occurrences to recover positions from
finite records. Neither recurrence nor a limiting density is assumed.

Cassaigne and Henry~\cite{CassaigneHenry2026} bound the number \(p(n)\)
of smooth words of length \(n\) over \(\{1,2\}\). Smoothness here
means that iterating the run-length encoding, discarding singleton
boundary runs at each step, stays over \(\{1,2\}\) until the word is
empty. For \(\rho=\log 3/\log(3/2)\), their bounds are
\[
 p(n)=\Omega(n^\rho),\qquad p(n)=O(n^{\rho+0.00023}).
\]
In version~6 this is Corollary~1.38 in the PDF (p.~10) and
Corollary~1.4 in the HTML. The upper bound uses Theorem~1.35(i)
in the PDF (Theorem~1.8(i) in the HTML) and Proposition~5.1 in both
formats. The latter gives a lower limit greater than \(0.49992\) for
the proportion of twos as smooth word length tends to infinity.
Their fixed point \(\kappa\) starts with \(221\), so \(K=1\kappa\).
Every factor of \(K\) is smooth, so inclusion alone transfers only
the upper bound. Our first proof permits all \(2^b\) top words of length
\(b\). For logarithmic moments we derive the coarse actual-factor bound
\(p_K(m)\leq2^{23}m^{12}\) directly. Neither proof imports the
Cassaigne--Henry estimate. Positive lower density of local excursions
and rectangular interval moments are distinct from letter-frequency
bounds, prefix recurrences and single-interval extremal questions.
No claim of global priority is made here.

\section{Local discrepancy and lower density}
\label{sec:local}

We prove Theorem~\ref{thm:local} by a finite counting argument. Write
\begin{equation}\label{eq:lc-count}
 C_{M,L}(N)=\#\left\{0\leq i<N\ \middle|\
     \max_{1\leq\ell\leq L}|D(i+\ell)-D(i)|>M\right\}.
\end{equation}
For the parameters in \eqref{eq:lc-scale} and \eqref{eq:lc-parameters}
we will prove the quantitative bound
\begin{equation}\label{eq:lc-density}
 \liminf_{N\to\infty}\frac{C_{M,L}(N)}{N}
 \geq \frac{1}{2^H(H+1)(L+1)} .
\end{equation}
The proof counts the levels at which a local minimum changes when
the radius of its window increases. Such a change costs at least
one unit of oscillation, but the divisibility implied by
\eqref{eq:intro-clock} forces many changes on every scale.

\subsection{Run boundaries and the finite obstruction}
\label{subsec:lc-run}

Recall that \(T(n)=\sum_{v<n}K_v\) is the boundary preceding run \(n\).
The first two runs of the classical sequence form the word \(122\).
After the first \(n\geq2\) runs have been written, their total length
is at least \(n+1\). Thus \(K_n\) is already available. Appending
\(K_n\) copies of \(1+(n\bmod 2)\) preserves the length bound for the
next step. This determines the sequence uniquely and gives
\begin{equation}\label{eq:lc-clock}
 \begin{gathered}
 K_{T(n)+v}=1+(n\bmod 2)\qquad(0\leq v<K_n),\\
 T(n+1)-T(n)=K_n,\quad 2T(n)=3n+E(n),\quad E(n)\equiv n\pmod 2.
 \end{gathered}
\end{equation}
In particular \(T\) is strictly increasing and \(n\leq T(n)\leq2n\).

Intervals of positions contain only integer points. The ancestor
\(A(x)\) satisfies \(T(A(x))\leq x<T(A(x)+1)\), so \(A\) is
nondecreasing and \(A(x+1)-A(x)\) is either zero or one.
In particular \(0\leq r(x)<K_{A(x)}\leq2\). Superscripts on
\(A,T\) denote iteration, with the zeroth iterate the identity.
For all nonnegative integers \(t,d\),
\begin{equation}\label{eq:lc-fiber}
 \{x\geq0\mid A^d x=t\}=[T^d(t),T^d(t+1)).
\end{equation}
Indeed, the preimage under \(A\) of an interval \([b,c)\) is the
union of the adjacent runs with indices \(b,\ldots,c-1\), hence is
\([T(b),T(c))\). This proves \eqref{eq:lc-fiber} by induction.

Choose any integer \(m\geq M\) with \(m\geq1\), for instance
\(m=\lceil M\rceil\). Define
\begin{equation}\label{eq:lc-scale}
 \begin{aligned}
 q&=4(m+3),& s&=8m(m+1)q^2,& R_0&=1,\\
 h_i&=8q^2\,2^{R_i},& n_i&=3^{h_i},&
 R_{i+1}&=R_i+2n_i
 \end{aligned}
\end{equation}
where the second line is applied successively for \(0\leq i<s\). Put
\begin{equation}\label{eq:lc-parameters}
 H=h_{s-1},\qquad B=2m+2\cdot3^H,\qquad
 R_*=R_s,\qquad L=2^H B+2R_*.
\end{equation}
All these integers are finite. For each \(i<s\), both \(4\) and
\(q^2\) divide \(h_i\), and \(h_i\) divides \(H\) since
\(H/h_i=2^{R_{s-1}-R_i}\). We will also use
\begin{equation}\label{eq:lc-size}
 h_i\geq 4(2R_i+2),
\end{equation}
which follows from \(2^{R_i}\geq R_i+1\).

Fix a root position \(a\geq R_*\). For \(0\leq j\leq H\) define
\begin{equation}\label{eq:lc-intervals}
 \begin{aligned}
 \alpha_j&=T^j(a),&\quad \beta_j&=T^j(a+B),\\
 I_j&=[\alpha_j,\beta_j),& \omega_j&=\beta_j-\alpha_j,\\
 \mathcal J_j&=[\alpha_j-R_*,\,\alpha_j+2^HB+R_*].
 \end{aligned}
\end{equation}
We have \(\alpha_j\geq R_*\) and \(B\leq \omega_j\leq2^jB\).
In particular \(\mathcal J_j\) contains the closed interval
\([\alpha_j-R_*,\beta_j+R_*]\), and its endpoints are at distance
\(L\). The inclusion of \(\beta_j\) will matter for the last run in
\(I_j\).

We claim that for every such \(a\) there are a level \(j\) and points
\(u<v\) of \(\mathcal J_j\) with \(|E(v)-E(u)|>m\). Suppose, to the contrary,
that
\begin{equation}\label{eq:lc-flat}
 |E(v)-E(u)|\leq m\qquad
 (0\leq j\leq H,\ u,v\in \mathcal J_j).
\end{equation}
We first estimate how often a position in \(I_r\) can be an ancestor
of points in a later interval.

\begin{lemma}\label{lem:lc-descendants}
Under \eqref{eq:lc-flat}, for \(r,d\geq0\) with \(r+d\leq H\)
and every subset \(V\) of \(I_r\),
\[
 \frac{\#\{x\in I_{r+d}\mid A^d x\in V\}}{\omega_{r+d}}
 \leq 2(m+1)\frac{\#V}{\omega_r}.
\]
\end{lemma}

\begin{proof}
For \(t\in I_r\), set \(v_e=T^e(t+1)-T^e(t)\) for \(0\leq e\leq d\).
Its two defining endpoints lie in
\([\alpha_{r+e},\beta_{r+e}]\). By \eqref{eq:lc-clock} and
\eqref{eq:lc-flat}, for \(e<d\) we have
\[
 2(v_{e+1}+m)\leq3(v_e+m),\qquad
 2(\omega_{r+e+1}-m)\geq3(\omega_{r+e}-m).
\]
Iterating from \(v_0=1\) gives
\[
 (v_d+m)(\omega_r-m)\leq(1+m)(\omega_{r+d}-m).
\]
Since \(\omega_r\geq2m\), this yields \(v_d \omega_r\leq2(m+1)\omega_{r+d}\).
By \eqref{eq:lc-fiber}, \(v_d\) is exactly the number of descendants
of \(t\), and all of them lie in \(I_{r+d}\). Summing over \(t\in V\)
proves the estimate.
\end{proof}

\subsection{Changes of a local minimum}
\label{subsec:lc-minimum}

For \(t\in I_r\) and \(0\leq R\leq R_*\), put
\[
 \mathcal W_R(t)=[t-R,t+R],\qquad
 g_R(t)=E(t)-\min_{v\in\mathcal W_R(t)} E(v).
\]
The window lies in \(\mathcal J_r\), including at the ends of \(I_r\).
Under \eqref{eq:lc-flat}, \(g_R(t)\) takes integer values from \(0\)
to \(m\) and is nondecreasing in \(R\). For \(0\leq r<H\) and
\(0\leq i<s\), let
\[
 X_{r,i}=\{t\in I_r\mid g_{R_i}(t)\ne g_{R_{i+1}}(t)\}.
\]
For fixed \(r,t\), every membership \(t\in X_{r,i}\) increases the
value of \(g\) by at least one. Hence there are at most \(m\) such
memberships. Summing first over \(t\) and then over the levels gives
\begin{equation}\label{eq:lc-upper}
 \sum_{i=0}^{s-1}\sum_{r=0}^{H-1}\frac{\#X_{r,i}}{\omega_r}\leq mH.
\end{equation}

We now fix a scale \(i\) and abbreviate
\[
 h=h_i,\qquad n=n_i=3^h,\qquad R=R_i.
\]
Fix \(0\leq j\leq H-h\). For every \(x\in I_{j+h}\), write
\[
 t_0(x)=x,\qquad t_k(x)=A^k x,\qquad
 d_k(x)=t_{k-1}(x)-T(t_k(x))\quad(1\leq k\leq h).
\]
By \eqref{eq:lc-fiber}, \(t_k(x)\in I_{j+h-k}\).
The offset satisfies \(0\leq d_k(x)<K_{t_k(x)}\leq2\).
For each \(x\), define the set of exceptional levels by
\[
 \mathcal F(x)=\{1\leq k\leq h\mid t_k(x)\in X_{j+h-k,i}\}.
\]
Consider an arbitrary block \(C=[u,u+n)\subseteq I_{j+h}\).
For \(x\in C\), the step bound for \(A\) gives
\(0\leq t_k(x)-t_k(u)\leq x-u<n\).
At every level \(k\) use a common minimum for the entire block \(C\).
Set
\[
 c_k=\min_{v\in\mathcal W_{R+n}(t_k(u))}E(v),\qquad
 b_k(x)=E(t_k(x))-c_k .
\]
The bound on the two centres gives
\[
 \mathcal W_R(t_k(x))
 \subseteq \mathcal W_{R+n}(t_k(u))
 \subseteq \mathcal W_{R+2n}(t_k(x)).
\]
Here \(R+2n=R_{i+1}\leq R_*\). In particular all three windows
lie in \(\mathcal J_{j+h-k}\), and the middle window contains \(t_k(x)\).
Thus \(0\leq b_k(x)\leq m\). If \(k\notin\mathcal F(x)\), the
two outer minima coincide. The middle minimum must equal them, so
\begin{equation}\label{eq:lc-recovery}
 b_k(x)=g_R(t_k(x))\qquad(k\notin\mathcal F(x)).
\end{equation}

\subsection{Distinguishing positions in a block}
\label{subsec:lc-code}

\begin{lemma}\label{lem:lc-code}
Under \eqref{eq:lc-flat}, every block \(C\) as above satisfies
\[
 \#\{x\in C\mid \#\mathcal F(x)\leq h/q^2\}<\frac{3^h}{2}.
\]
\end{lemma}

\begin{proof}
For a centre \(t\geq R\), write
\(w_R^{\mathrm c}(t)=K_{t-R}\cdots K_{t+R}\). Introduce a blank symbol
\(\bot\) distinct from the integers \(0,\ldots,m\), and set
\[
 z_k(x)=
 \begin{cases}
 b_k(x) & \text{if }k\in\mathcal F(x),\\
 \bot   & \text{otherwise}.
 \end{cases}
\]
To each \(x\in C\) assign the record
\begin{equation}\label{eq:lc-record}
 \left(w_R^{\mathrm c}(t_h(x)),\ (d_k(x))_{k=1}^h,\ (z_k(x))_{k=1}^h\right).
\end{equation}
We prove injectivity on \(C\) before counting the records with few
nonblank entries. Since \(C\) is fixed throughout, each \(c_k\) is
common to all the records being compared.

Suppose we know \(w_R^{\mathrm c}(t_k(x))\), with \(k\geq1\). For a word
\(w=w_0\cdots w_{2R}\), let
\(P_w(\ell)=\sum_{0\leq v<\ell}(2w_v-3)\). If \(w=w_R^{\mathrm c}(t)\), then
\[
 g_R(t)=P_w(R)-\min_{0\leq\ell\leq2R}P_w(\ell),
\]
since \(P_w(\ell)=E(t-R+\ell)-E(t-R)\).
Thus \eqref{eq:lc-recovery} gives \(b_k(x)\) whenever the entry
\(z_k(x)\) is blank. Otherwise the entry itself gives \(b_k(x)\).
In either case, \eqref{eq:lc-clock} determines the parity
\[
 t_k(x)\equiv b_k(x)+c_k\pmod 2.
\]
This specifies the symbol of the central run. Alternation specifies
the other run symbols, and the letters of \(w_R^{\mathrm c}(t_k(x))\) give
their lengths. Expand these \(2R+1\) runs. The offset \(d_k(x)\)
identifies \(t_{k-1}(x)\) within the central run. There are \(R\)
complete runs on either side of that run, hence at least \(R\)
available letters on either side of the identified position.
Taking the centred word of length \(2R+1\) gives exactly
\(w_R^{\mathrm c}(t_{k-1}(x))\). Descending from \(k=h\) to \(k=1\) therefore
recovers every \(b_k(x)\).

The clock identity now gives
\[
 2t_{k-1}(x)=3t_k(x)+b_k(x)+c_k+2d_k(x).
\]
For two points \(x,y\in C\) with equal records, subtraction and
iteration yield
\begin{equation}\label{eq:lc-divisibility}
 2^h(x-y)=3^h\bigl(t_h(x)-t_h(y)\bigr).
\end{equation}
Coprimality implies \(3^h\mid x-y\). As \(|x-y|<3^h\), we obtain
\(x=y\).

It remains to count correction strings with at most \(h/q^2\)
nonblank entries. Divide such a string into \(h/q\) groups of length
\(q\). One bit per group indicates whether it contains a nonblank
entry. At most \(h/q^2\) groups are marked. Concatenate the full
contents of the marked groups in their original order, then pad with
blanks to exactly \(h/q\) symbols. The bits specify the number and
locations of the marked groups, so the padding is unambiguous.
All these lengths are integers because \(q^2\mid h\). The number of
possible correction strings is therefore at most
\[
 2^{h/q}(m+2)^{h/q}
   =\bigl(2(m+2)\bigr)^{h/q}\leq2^{h/4},
\]
where \(2(m+2)\leq2^{m+3}=2^{q/4}\).
The top word and the offsets allow at most \(2^{2R+1}\) and \(2^h\)
choices, respectively. By \eqref{eq:lc-size}, the number of records
under consideration is at most
\[
 2^{2R+1}2^h2^{h/4}
     \leq 2^{h/4-1}2^h2^{h/4}
     =\tfrac12\,2^{3h/2}<\tfrac12\,3^h ,
\]
since \(8<9\) and \(h>0\). Injectivity proves the lemma.
\end{proof}

\subsection{Summing the changes and obtaining lower density}
\label{subsec:lc-density}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:local}]
At the fixed scale \(i\), partition \(I_{j+h}\) from its left end into
full blocks of length \(n=3^h\) and a remainder of length less than \(n\).
The full blocks cover at least half the interval because
\(\omega_{j+h}\geq B\geq2n\). By Lemma~\ref{lem:lc-code}, in each such
block more than half the positions have more than \(h/q^2\)
exceptional levels. It follows that
\[
 \sum_{x\in I_{j+h}}\#\mathcal F(x)>
                 \frac{\omega_{j+h}h}{4q^2}.
\]
Counting the same incidences by the level of the ancestor and applying
Lemma~\ref{lem:lc-descendants}, we obtain
\begin{align*}
 \sum_{x\in I_{j+h}}\#\mathcal F(x)
 &=\sum_{r=j}^{j+h-1}
       \#\{x\in I_{j+h}\mid A^{j+h-r}x\in X_{r,i}\}\\
 &\leq 2(m+1)\omega_{j+h}
             \sum_{r=j}^{j+h-1}\frac{\#X_{r,i}}{\omega_r}.
\end{align*}
Combining these two bounds gives
\[
 \sum_{r=j}^{j+h-1}\frac{\#X_{r,i}}{\omega_r}
      >\frac{h}{8(m+1)q^2}.
\]
Since \(h\mid H\), the choices \(j=0,h,\ldots,H-h\) partition the
level indices \(0,\ldots,H-1\) into consecutive groups of length \(h\).
Consequently, for each scale \(i\),
\[
 \sum_{r=0}^{H-1}\frac{\#X_{r,i}}{\omega_r}
       >\frac{H}{8(m+1)q^2}.
\]
Summing over the \(s=8m(m+1)q^2\) scales gives a strict lower bound
of \(mH\), contradicting \eqref{eq:lc-upper}. This proves the finite
claim for every \(a\geq R_*\).

For each such \(a\), choose a level \(j\) and a pair \(u<v\) in \(\mathcal J_j\)
with \(|E(v)-E(u)|>m\). We have \(1\leq v-u\leq L\) and
\(|D(v)-D(u)|>M\). Moreover, by \eqref{eq:lc-intervals},
\[
 u=T^j(a)-R_*+k,\qquad 0\leq j\leq H,\quad 0\leq k\leq L .
\]
For each pair \((j,k)\), the right side is strictly increasing in \(a\).
Thus the same start \(u\) can be chosen for at most \((H+1)(L+1)\)
roots. For a positive integer \(U\), all the roots
\(R_*,\ldots,R_*+U-1\) yield starts strictly below
\(2^H(R_*+U)+L\), since \(T^j(a)\leq2^j a\). Hence
\[
 (H+1)(L+1)\,C_{M,L}\bigl(2^H(R_*+U)+L\bigr)\geq U .
\]
For every sufficiently large \(N\), take
\(U=\lfloor(N-L)/2^H\rfloor-R_*\). This integer is positive,
\(2^H(R_*+U)+L\leq N\), and \(U/N\to2^{-H}\).
Monotonicity of the count in \(N\) now gives \eqref{eq:lc-density}.
\end{proof}

\subsection{Matchings of bounded length}
\label{subsec:lc-matching}

\begin{corollary}\label{cor:pairing}
Fix an integer \(d\geq0\). For each \(N\) choose a partial matching
of positions in \([0,N)\) into disjoint pairs \(\{x,y\}\) with
\(K_x\ne K_y\) and \(|x-y|\leq d\). Let \(U_N\) be the unmatched
positions. Uniformly over these choices,
\[
 \liminf_{N\to\infty}\frac{\#U_N}{N}
    \geq \frac{1}{L\,2^H(H+1)(L+1)}>0 ,
\]
where \(H,L\) are given by \eqref{eq:lc-scale} and
\eqref{eq:lc-parameters} with \(m=2d+1\). The same bound holds if
\(U_N\) consists of positions in \([0,N)\) left unmatched by a matching
of the entire sequence with the same restrictions.
\end{corollary}

\begin{proof}
For \(I=[i,i+\ell)\subseteq[0,N)\), each pair in \(I\) contributes
zero to \(D(i+\ell)-D(i)\). A pair meeting \(I\) in just one point
has that point among the first \(d\) or last \(d\) positions of \(I\).
These sets cover at most \(2d\) positions even if they overlap.
Disjointness therefore gives, in either setting,
\[
 |D(i+\ell)-D(i)|\leq 2d+\#(U_N\cap I).
\]
Take \(M=m=2d+1\). For every start counted by \(C_{M,L}(N)\)
with \(i+L\leq N\), we have \(U_N\cap[i,i+L)\ne\varnothing\).
Each \(u\in U_N\) can account for at most \(L\) such starts, since
\(u-L+1\leq i\leq u\). At most \(L-1\) starts have \(i+L>N\), even
when \(N<L\). Thus for every matching,
\[
 C_{M,L}(N)\leq L\,\#U_N+L-1 .
\]
Divide by \(N\) and apply \eqref{eq:lc-density}.
\end{proof}

\section{The logarithmic obstruction and genuine prefix laws}
\label{sec:lg-prefix}

\subsection{A common bound at arbitrarily large lengths}

Write \(G_0(u)=\log(2+u)\) for \(u\geq0\), with natural logarithms.
For positive integers \(L,N\) put
\begin{equation}\label{eq:lg-array}
 B_G(L,N)=\frac{1}{LN}\sum_{\ell=1}^L\sum_{i=0}^{N-1}
 G\bigl(|D(i+\ell)-D(i)|\bigr).
\end{equation}
The two indices play different roles in the argument. We shall pass
to limits of the distributions of the \(N\) starting positions while
holding \(L\) fixed. We then need the resulting bounds for many
different values of \(L\) under the \emph{same} distribution.

For fixed \(L\), every argument of \(G\) in \eqref{eq:lg-array}
belongs to \(\{0,\ldots,L\}\), so the inner upper limit is a finite
real number for any real-valued \(G\). Consequently
\(\lim_{L\to\infty}\limsup_{N\to\infty}B_G(L,N)=+\infty\)
is equivalent to
\begin{equation}\label{eq:lg-quantifiers}
 \forall b\in\mathbb R\quad \exists L_0\geq1\quad
 \forall L\geq L_0\quad \forall N_0\geq1\quad
 \exists N\geq N_0 \quad B_G(L,N)>b .
\end{equation}
Indeed, an inner upper limit greater than \(b\) gives arbitrarily
large witnesses \(N\). Conversely, the witnesses for \(b+1\) give
an inner upper limit at least \(b+1\) for every sufficiently large
\(L\).

Suppose, towards a contradiction, that the divergence fails for
\(G_0\). Negating \eqref{eq:lg-quantifiers} gives \(B\in\mathbb R\)
and an unbounded set \(\mathcal L\) of positive integers such that
\begin{equation}\label{eq:lg-obstruction}
 \forall L\in\mathcal L\quad \exists N_L\geq1\quad
 \forall N\geq N_L \qquad B_{G_0}(L,N)\leq B .
\end{equation}
Indeed the negation first supplies one threshold \(B\). For every
proposed \(L_0\) there is then an \(L\geq L_0\) for which some
positive cutoff excludes all witnesses above \(B\). We take
\(\mathcal L\) to consist of all such lengths. In particular
\(B\geq\log 2\). The cutoff \(N_L\) may depend on \(L\).

The eventual bound in the starting-position index will be important.
When we replace a prefix by the list of runs that start in it, its
length changes. A bound known only at selected prefix sizes could
be lost in that passage. For a fixed \(L\in\mathcal L\), every
sequence of prefix sizes tending to infinity eventually exceeds
\(N_L\), including the sequence of sizes arising at the parent
level.

\subsection{The two-sided hull and the derivative of a prefix law}

Give \(X=\{1,2\}^{\mathbb Z}\) the product topology and let
\((Sx)(j)=x(j+1)\). Thus \(X\) is compact and metrizable, and
\(S\) is a homeomorphism. We use the letter values \(1,2\)
throughout, so the binary coordinate of a letter is its value
minus one. Write
\[
 f(x)=2x(0)-3,\qquad
 F_\ell(x)=\sum_{j=0}^{\ell-1} f(S^j x),\qquad
 \Psi_L(x)=\frac1L\sum_{\ell=1}^L\log(2+|F_\ell(x)|).
\]
These functions depend on finitely many coordinates. Extend the
given one-sided \(K\) to \(\widetilde K\in X\) by putting
\(\widetilde K(j)=2\) for \(j<0\). Put \(x_i=S^i\widetilde K\)
for \(i\geq0\) and form the empirical probabilities
\[
 \pi_n=\frac1{n+1}\sum_{i=0}^n\delta_{x_i},\qquad n\geq0 .
\]
The sign convention \(E=-D\) gives
\(F_\ell(x_i)=E(i+\ell)-E(i)\), whence
\begin{equation}\label{eq:lg-prefix}
 \int_X\Psi_L\,d\pi_n
 =\frac{1}{L(n+1)}\sum_{t=0}^{L-1}\sum_{i=0}^{n}
       \log\bigl(2+|D(i+t+1)-D(i)|\bigr)
 = B_{G_0}(L,n+1).
\end{equation}
Even for \(i=n\) the entire interval is read in \(K\). In
particular there is no boundary error in this identity.

Let \(X_K\) consist of the \(x\in X\) for which every centered
block \(x[-m,m]\) occurs in \(K\), with center at some \(i\geq m\).
For a fixed \(m\) the condition defines a clopen set \(V_m\),
since it selects a finite union of cylinders. Hence
\(X_K=\bigcap_{m\geq0}V_m\) is closed. In fact each centered
block of a row in \(X_K\) occurs arbitrarily far out in \(K\).
Taking an occurrence of \(x[-m-q,m+q]\) gives an occurrence of
\(x[-m,m]\) starting at an index at least \(q\). The same argument
with a larger block around a translated window shows that \(X_K\)
is invariant under every integer power of \(S\). Every run in a
row of \(X_K\) has length one or two. A longer run would give
three equal consecutive letters in \(K\), whose run lengths are
the letters of \(K\) itself. The argument concerns the factors
seen in \(X_K\) and requires no recurrence assumption on \(K\).

Let \(C=\{x\in X\mid x(-1)\ne x(0)\}\), a clopen set of run
starts. On \(C\cap X_K\) let \(r(x)\) list the lengths of the
successive complete runs, indexing by zero the run that starts at
the origin. For taking limits it is useful to extend the reader
\(r\) continuously to all of \(X\). Starting at position \(j=0\),
write down two if \(x(j)=x(j+1)\) and one otherwise, and advance
by the number written. This gives coordinates \(0,1,\ldots\).
Starting again at zero, compare \(x(j-2)\) and \(x(j-1)\) by the
same rule and go back by the number written. This gives coordinates
\(-1,-2,\ldots\). Each output coordinate requires only finitely
many input letters. More precisely, to determine \(r(x)[-m,m]\)
it suffices to inspect \(x[-2m-2,2m+2]\), since every step moves
at most two places. On \(C\cap X_K\) the rule reads whole runs in
both directions. Its values on the artificial left tail of
\(\widetilde K\) will make the finite prefix identities exact.

Recall that \(T(q)=\sum_{j<q}K_j\) and
\(T(A(n))\leq n<T(A(n)+1)\). The first letter of \(K\) is one,
so the left extension makes zero a run start. The run starting at
\(T(q)\) has length \(K_q\). Reading forward from there recovers
\(K_q,K_{q+1},\ldots\). Reading backwards recovers the \(q\)
preceding run lengths in reverse order and then produces only
twos, including when \(q=0\).
Consequently
\[
 x_i\in C\ \Longleftrightarrow\ i=T(A(i)),\qquad
 r(x_{T(q)})=x_q .
\]
In particular the cuts among \(0,\ldots,n\) are precisely
\(T(0),\ldots,T(A(n))\), including the last cut even if its run
continues past \(n\). For every continuous real test \(g\) on \(X\)
we therefore have
\begin{equation}\label{eq:lg-parent}
 \int_C g(r(x))\,d\pi_n(x)
   =\frac{1}{n+1}\sum_{q=0}^{A(n)}g(x_q)
   =\frac{A(n)+1}{n+1}\int_X g\,d\pi_{A(n)} .
\end{equation}
Taking \(g=1\) identifies the prefactor with \(\pi_n(C)\).
Taking \(g(x)=x(0)\) counts the total length of these runs and gives
\begin{equation}\label{eq:lg-endpoint}
 1\leq \int_C r(x)(0)\,d\pi_n(x)
    =\frac{T(A(n)+1)}{n+1}\leq 1+\frac1{n+1}.
\end{equation}
Indeed \(T(A(n)+1)>n\), while
\(T(A(n)+1)=T(A(n))+K_{A(n)}\leq n+2\).

\begin{lemma}[A law fixed by the run derivative]\label{lem:lg-law}
Under \eqref{eq:lg-obstruction} there is a Borel probability
\(\eta\) on \(X\) such that
\begin{equation}\label{eq:lg-law}
 \eta(X_K)=1,\qquad S_*\eta=\eta,\qquad
 r_*(\eta|_C)=\tfrac23\eta,\qquad
 \int_X\Psi_L\,d\eta\leq B\quad(L\in\mathcal L).
\end{equation}
Here \(\eta|_C\) denotes restriction without normalization.
\end{lemma}

\begin{proof}
Call a weak limit of \(\pi_{n_j}\), with \(n_j\to\infty\), a
\emph{prefix law}. Such laws exist by weak compactness of the
probabilities on the compact metric space \(X\). Here one can
see this compactness directly by extracting a subsequence on which
all cylinder probabilities converge, since there are countably many
finite windows and patterns. The limits define a finitely additive
probability on the algebra of clopen sets. Indeed, each clopen set
is a finite union of cylinders by compactness, and any finite
collection of these sets can be tested on a single common window.
A decreasing sequence of clopen sets with empty intersection is
eventually empty, again by compactness. This gives continuity at the
empty set, so the probabilities extend to a Borel probability.
Continuous functions are uniformly approximable by functions
constant on the cells of a finite window partition. Thus convergence
on cylinders gives weak convergence. The same argument applies to
sequences of measures of mass at most one.

We first establish properties shared by every prefix law \(\mu\).
For each continuous \(g\) we have
\[
 \int_X (g\circ S-g)\,d\pi_n
 =\frac{g(x_{n+1})-g(x_0)}{n+1}\longrightarrow0.
\]
This proves \(S_*\mu=\mu\). For any fixed \(m\), we have
\(x_i\in V_m\) whenever \(i\geq m\). The indicator of \(X\setminus
V_m\) is continuous, and its \(\pi_n\)-integral is at most
\(m/(n+1)\). Passing to the limit and intersecting over all \(m\)
gives \(\mu(X_K)=1\). Finally fix
\(L\in\mathcal L\). Once \(n_j+1\geq N_L\), \eqref{eq:lg-prefix}
gives \(\int\Psi_L\,d\pi_{n_j}\leq B\). Continuity of \(\Psi_L\)
passes this inequality to \(\mu\). Thus the same set
\(\mathcal L\) works for every prefix law.

We next show that the bounds force zero drift. Put
\(b_\mu=\int f\,d\mu\) and
\(a_t=\int\log(2+|F_t|)\,d\mu\). Invariance gives
\(\int F_t\,d\mu=t b_\mu\). For any real \(P>0\) set \(M=e^P\).
Since \(|F_t|\leq t\), we have the pointwise estimate
\[
 P|F_t|\leq t\log(2+|F_t|)+PM.
\]
When \(|F_t|\leq M\) the last term suffices, and for
\(|F_t|>M\) the logarithm exceeds \(P\). Integration and the
triangle inequality give, for \(t\geq1\),
\[
 a_t\geq P|b_\mu|-\frac{PM}{t}.
\]
If \(b_\mu\ne0\), take \(P=(2(B+1)+1)/|b_\mu|\) and fix an
integer \(k>PM\). Then \(a_t\geq2(B+1)\) for every \(t\geq k\).
Choose \(L\in\mathcal L\) with \(L>2k\). Since the remaining
terms are nonnegative,
\[
 \int_X\Psi_L\,d\mu=\frac1L\sum_{t=1}^L a_t
 \geq\frac{L-k}{L}\,2(B+1)>B,
\]
a contradiction. Hence every prefix law satisfies
\begin{equation}\label{eq:lg-drift}
 \int_X f\,d\mu=0,\qquad \int_X x(0)\,d\mu(x)=\tfrac32 .
\end{equation}
Both conclusions have been deduced under
\eqref{eq:lg-obstruction}. They require no initial hypothesis
about letter densities in the given sequence.

We now follow the run lengths of the very prefixes that yielded
\(\mu\). Pass to a further subsequence along which
\(\pi_{A(n_j)}\) converges weakly to a probability \(\nu\). For
each \(q\), the inequality \(n_j\geq T(q)\) implies
\(A(n_j)\geq q\), so \(A(n_j)\to\infty\). This makes \(\nu\)
another prefix law. In \eqref{eq:lg-parent} the integrand
\(\mathbf 1_C(g\circ r)\) is continuous and the prefactor tends
to \(\mu(C)\). We obtain, for every continuous \(g\),
\[
 \int_C g(r(x))\,d\mu(x)=\mu(C)\int_X g\,d\nu .
\]
For the test \(g(x)=x(0)\) the left side equals one by
\eqref{eq:lg-endpoint}. In particular \(\mu(C)\geq1/2\), since
the letter values are at most two. Up to this point the relation
between the two laws uses only the complete runs in the original
prefixes and weak convergence. In particular one can normalize the
restricted measure and recover the parent law uniquely, regardless
of which further subsequence gave the limit \(\nu\).

The logarithmic bound now determines the normalizing constant.
Apply \eqref{eq:lg-drift} to the parent law \(\nu\) to obtain
\(1=\mu(C)\int_X x(0)\,d\nu(x)=(3/2)\mu(C)\). Thus
\[
 \mu(C)=\tfrac23,\qquad
 r_*(\mu|_C)=\tfrac23\nu .
\]
In particular the normalized derivative
\(\partial_r\mu=\mu(C)^{-1}r_*(\mu|_C)\) is well defined and
is itself a prefix law. The common value of the cut mass is crucial
when we take averages of such laws.

Start with any prefix law \(\mu_0\), set
\(\mu_{j+1}=\partial_r\mu_j\), and take a weak limit \(\eta\)
of a subsequence of
\[
 \overline\mu_p=\frac1p\sum_{j=0}^{p-1}\mu_j,\qquad p\to\infty .
\]
Each average is shift invariant, gives full mass to \(X_K\), and
satisfies every bound for \(L\in\mathcal L\). These properties
pass to \(\eta\) by continuity of the tests used above. Moreover,
for any continuous \(g\),
\[
 \int_C g(r(x))\,d\overline\mu_p(x)
       -\frac23\int_X g\,d\overline\mu_p
 =\frac{2}{3p}\left(\int_X g\,d\mu_p-\int_X g\,d\mu_0\right).
\]
The right side tends to zero since \(g\) is bounded. Passing to
the limit on the left proves the remaining identity in
\eqref{eq:lg-law}. The construction uses genuine prefix laws at
each step of the derivative orbit. We need only the stated
properties of their averaged limit \(\eta\), which need not be
identified with a single prefix law.
\end{proof}

\subsection{An integer potential with finite logarithmic moment}

The cofinal estimates in Lemma~\ref{lem:lg-law} control a sum
of logarithms. To use them at many successive run levels we need a
single measurable function whose differences recover the entire
cocycle. We obtain it by recording the endpoint of each orbit
segment together with its signed sum. The logarithmic bound first
controls escape in the integer coordinate of this joint distribution.
It then controls the size of a distinguished integer chosen in each
fiber.

\begin{lemma}[Integer potential]\label{lem:lg-potential}
Let \(\eta\) be an \(S\)-invariant Borel probability on \(X\)
with \(\int_X\Psi_L\,d\eta\leq B\) for \(L\) in an unbounded set
\(\mathcal L\) of positive integers. There is a Borel measurable
\(H\colon X\to\mathbb Z\) such that
\begin{equation}\label{eq:lg-potential}
 H(Sx)-H(x)=f(x)\quad\text{for \(\eta\)-almost every \(x\)},\qquad
 \int_X\log(2+|H(x)|)\,d\eta(x)<\infty .
\end{equation}
\end{lemma}

\begin{proof}
Give \(\mathbb Z\) the discrete topology and consider the continuous
skew product on \(X\times\mathbb Z\) given by
\[
 U(x,z)=(Sx,z+f(x)).
\]
Let \(\iota(x)=(x,0)\). By addition of successive increments,
\(U^\ell \iota(x)=(S^\ell x,F_\ell(x))\). For \(L\in\mathcal L\) form
\[
 \xi_L=\frac1L\sum_{\ell=1}^L (U^\ell\circ \iota)_*\eta .
\]
Its first marginal is exactly \(\eta\), since every term projects
to \((S^\ell)_*\eta=\eta\). Writing \(q(z)=\log(2+|z|)\), we have
\begin{equation}\label{eq:lg-skew-moment}
 \int_{X\times\mathbb Z} q(z)\,d\xi_L(x,z)
 =\frac1L\sum_{\ell=1}^L\int_X q(F_\ell(x))\,d\eta(x)
 =\int_X\Psi_L\,d\eta\leq B .
\end{equation}
In particular the time indices in the skew average are exactly
the interval lengths in \eqref{eq:lg-array}.

For each integer \(M\geq1\), the set \(X\times\{-M,\ldots,M\}\) is
compact, and the mass of its complement under any \(\xi_L\) is
at most \(B/\log(2+M)\). Thus these probabilities form a tight
family. We may take a sequence of \(L\)'s in \(\mathcal L\)
tending to infinity along which \(\xi_L\) converges weakly to a
probability \(\xi\). To see the compactness directly in this
setting, restrict \(\xi_L\) to each slice \(X\times\{z\}\) and
view the restriction as a measure of mass at most one on \(X\).
By weak compactness on \(X\) and a diagonal extraction we can
arrange convergence on every slice. For each \(M\), the total
limiting mass in the displayed compact set then lies between
\(1-B/\log(2+M)\) and one. The sum of the slice limits therefore
has mass one. A bounded continuous test can first be integrated
on the finitely many slices with \(|z|\leq M\). The omitted
integrals for both the approximating and limiting laws are bounded
in absolute value by the uniform norm of the test times
\(B/\log(2+M)\), which proves the asserted weak convergence.

Tests depending only on \(x\) show that the first marginal of
\(\xi\) is \(\eta\). For any bounded continuous real test \(v\)
on the product, telescoping gives
\[
 \int (v\circ U-v)\,d\xi_L
  =\frac1L\int_X
     \bigl(v(U^{L+1}\iota(x))-v(U\iota(x))\bigr)\,d\eta(x).
\]
The absolute value is at most \(2\|v\|_\infty/L\).
Both functions on the left are bounded and continuous, so that
\(U_*\xi=\xi\). To pass \eqref{eq:lg-skew-moment} to the limit,
use the bounded continuous tests \(\min\{q(z),m\}\) for positive
integers \(m\). Each has \(\xi\)-integral at most \(B\).
Monotone convergence now gives
\begin{equation}\label{eq:lg-skew-bound}
 \int_{X\times\mathbb Z}q(z)\,d\xi(x,z)\leq B .
\end{equation}

Disintegrate \(\xi\) over its first marginal and write
\(\kappa_x\) for the conditional probability on \(\mathbb Z\).
For clarity, on this countable fiber one can obtain the conditional
probabilities by taking, for each \(z\in\mathbb Z\), the
Radon--Nikodym derivative \(p_z\) of
\(A\mapsto\xi(A\times\{z\})\) with respect to \(\eta\).
These measures are dominated by \(\eta\), and their sum is \(\eta\).
We may therefore take nonnegative Borel versions with
\(\sum_z p_z(x)=1\) almost everywhere. Where the sum is one put
\(\kappa_x(\{z\})=p_z(x)\), and on the exceptional null set
assign unit mass to zero. The resulting probabilities satisfy
\[
 \xi(A\times I)=\int_A\kappa_x(I)\,d\eta(x)
 \qquad(A\subset X\ \text{Borel},\ I\subset\mathbb Z).
\]
All the functions \(x\mapsto\kappa_x(I)\) are measurable, being
countable sums of measurable functions. In particular let
\(I_j=\{z\in\mathbb Z\mid z\leq j\}\) and \(P_j(x)=\kappa_x(I_j)\).

We check how this entire family of distribution functions changes
under a shift. Fix \(d\in\{-1,1\}\) and a Borel subset \(A\) of
\(\{x\mid f(x)=d\}\). The image \(SA\) is Borel, and injectivity
of \(S\) gives
\[
 U^{-1}(SA\times I_j)=A\times I_{j-d}.
\]
Using first invariance of \(\eta\) under the invertible \(S\),
and then invariance of \(\xi\) under \(U\), we obtain
\[
 \int_A P_j(Sx)\,d\eta(x)
   =\xi(SA\times I_j)
   =\xi(A\times I_{j-d})
   =\int_A P_{j-d}(x)\,d\eta(x).
\]
As \(A\) ranges over all Borel subsets of the level set, these
equalities force equality of the integrands almost everywhere
there. Indeed, taking the subset on which one integrand exceeds
the other by at least \(1/m\) shows that this subset has measure
zero for every positive integer \(m\), in either order. Combining
the two level sets and intersecting over the countably many
thresholds gives
\begin{equation}\label{eq:lg-shift-cdf}
 P_j(Sx)=P_{j-f(x)}(x)\qquad\text{for every \(j\in\mathbb Z\)}
\end{equation}
on one set of full \(\eta\)-measure. The simultaneous assertion
allows the threshold to depend on \(x\).

Define the lower median
\[
 H(x)=\min\{j\in\mathbb Z\mid P_j(x)\geq\tfrac12\}.
\]
The minimum exists since \(P_j(x)\) tends to zero at the negative
end of \(\mathbb Z\) and to one at the positive end. Also
\(\{H\leq j\}=\{P_j\geq1/2\}\), which proves measurability.
By \eqref{eq:lg-shift-cdf} the set of thresholds attaining one
half or more at \(Sx\) is the translate by \(f(x)\) of the
corresponding set at \(x\). The least elements thus satisfy
\(H(Sx)=H(x)+f(x)\) almost everywhere. Choosing the least such
threshold fixes the choice even if there is a gap between two
successive atoms with cumulative mass exactly one half in the gap.

It remains to control the size of this particular representative.
If \(H(x)\geq0\), then
\(\kappa_x(\{z\mid z\geq H(x)\})=1-P_{H(x)-1}(x)>1/2\).
If \(H(x)<0\), then
\(\kappa_x(\{z\mid z\leq H(x)\})=P_{H(x)}(x)\geq1/2\).
In either case a set of conditional mass at least one half has
\(|z|\geq |H(x)|\). Since \(q\) is nonnegative and increases
with absolute value,
\[
 \tfrac12 q(H(x))\leq\sum_{z\in\mathbb Z}q(z)\kappa_x(\{z\}).
\]
Integrating, interchanging the nonnegative sum and integral, and
using \eqref{eq:lg-skew-bound} gives
\[
 \int_X q(H(x))\,d\eta(x)\leq2B.
\]
This proves \eqref{eq:lg-potential}.
\end{proof}

Apply Lemma~\ref{lem:lg-potential} to the law of
Lemma~\ref{lem:lg-law}. We shall use only the integrability of
\(\log(2+|H|)\). In particular, any subsequent cancellation
involving unbounded displacements must be justified without a
first moment for \(H\).

To accommodate changes of origin in either direction, fix the set
\begin{equation}\label{eq:lg-core}
 X_*=\bigcap_{k\in\mathbb Z}S^{-k}
   \{x\in X_K\mid H(Sx)-H(x)=f(x)\}.
\end{equation}
Since \(S\) is invertible and preserves \(\eta\), this is a Borel,
\(S\)-invariant set of full measure. By \eqref{eq:lg-law},
\(\eta(C\cap r^{-1}(X\setminus X_*))=0\) as well. Thus for almost
every cut, both its row and its parent belong to \(X_*\). On each
such row the support condition and the cocycle equation hold at
every integer translate. In particular, for \(x\in X_*\),
\(k\in\mathbb Z\) and \(\ell\geq1\), telescoping gives
\[
 H(S^{k+\ell}x)-H(S^k x)=F_\ell(S^k x).
\]
The identity is simultaneous in \(k\), so it remains available
when the new origin is chosen as a function of the row itself.

\section{Corrected grids and preservation of the full law}
\label{sec:lg-corrected-grids}

Fix the probability $\eta$ and integer potential $H$ from
Lemmas~\ref{lem:lg-law} and~\ref{lem:lg-potential}.  We use the convention
$(Sx)(j)=x(j+1)$ on $X=\{1,2\}^{\mathbb Z}$.  Put
$C=\{x:x(-1)\ne x(0)\}$ and write $r$ for the complete-run reader.
Thus
\[
 S_*\eta=\eta,\qquad r_*(\eta|_C)=\tfrac23\eta,\qquad
 H(Sy)-H(y)=2y(0)-3\quad(y\in X_*).
\]
Here $X_*$ is the conull set in \eqref{eq:lg-core} on which membership
in $X_K$ and the cocycle equation hold at every integer translate.
No row of $X_K$ contains three consecutive equal letters.  Consequently
almost every row consists of runs of length one or two on both sides
of the origin.

Our aim is to follow many displacements of a single point through a
sequence of expansions.  Each expansion requires a choice of its first
letter.  We retain the information needed to make that choice as part
of the point, so that all displacements can use the same direction
bits.  The key probability calculation concerns one expansion.  It
must transport the entire law, since the choices retained at one step
enter the next step.

\subsection{Decorated rows and the return to a run start}

Write $[z]_P$ for the remainder in $\{0,\ldots,P-1\}$ of an integer
$z$ modulo a positive integer $P$.  A decorated row is a pair
$p=(x,n)$ in $\mathcal Y=X\times\{0,1,\ldots\}$.  The binary digits of
$n$ form a stack, with the newest bit in the least significant place.
The depth will be known at each stage, so leading zeros cause no
ambiguity.  Use the maps and set
\[
 T(x,n)=(Sx,n),\qquad \pi(x,n)=x,\qquad \widehat C=\pi^{-1}C.
\]
We shall work with probabilities $\rho$ on $\mathcal Y$ satisfying
\begin{equation}\label{eq:lg-decor-law}
 \pi_*\rho=\eta,\qquad T_*\rho=\rho .
\end{equation}
The initial law $\rho_0$ of $(x,0)$ for $x$ of law $\eta$ has these
properties.  The first equality concerns the marginal after averaging
over all stacks.  The stack may be correlated with the row.  The
second equality allows us to test the shifted row and the unchanged
stack together.  In particular a bounded test may use one function
of the row when the low bit is zero and a different function when
the low bit is one.  Such tests will appear when we expand a row
and discard its low bit.

For $y\in X$ and $b\in\{0,1\}$, let $E_b(y)$ be the bilateral expansion
with run lengths $y(j)$, with run zero starting at coordinate zero,
and with first letter $1+[b+H(y)]_2$.  The letter alternates at each
run boundary in both directions.  More explicitly, let $A_y(0)=0$
and define $A_y(j+1)-A_y(j)=y(j)$ for all $j\in\mathbb Z$.  The
integer interval $[A_y(j),A_y(j+1))$ carries the letter
$1+[b+H(y)+j]_2$.  These intervals partition $\mathbb Z$.  Once the
first letter is specified, a fixed output coordinate is determined by
finitely many input coordinates because every length is positive.
This proves measurability of $E_b$ by splitting according to the
measurable initial phase.  At each $y$ satisfying the cocycle,
$H(Sy)-H(y)$ is odd.  The initial phase therefore flips, and moving
the origin across the first run gives the identity
\begin{equation}\label{eq:lg-expand-shift}
 E_b(Sy)=S^{y(0)}E_b(y).
\end{equation}
To check this across the origin, observe that
$A_{Sy}(j)=A_y(j+1)-y(0)$ for every integer $j$.  The formula holds
at zero and both sides have the same increments everywhere.  Thus
run $j$ on the left corresponds exactly to run $j+1$ on the right.
The parity change of the phase makes their letters agree.  In
particular, the old run zero occupies the whole interval
$[-y(0),0)$ after the shift, as required for a complete run on
the negative side.

At a start $p=(x,n)\in\widehat C$, put
\[
 b(x)=[x(0)-1-H(r x)]_2,\qquad Jp=(r x,2n+b(x)).
\]
In the opposite direction define
\[
 J^{\downarrow}(y,m)=\bigl(E_{[m]_2}(y),\lfloor m/2\rfloor\bigr).
\]
On rows with no triples the reader records each complete length at
a start, and the bit restores the initial letter.  The preceding run
ends at coordinate $-1$ and has the opposite letter.  Reading
consecutively to either side thus proves $J^{\downarrow}(Jp)=p$ at every such
start.  We use the total measurable reader to define $J$ elsewhere.

Define the parent law by
\[
 \rho^+=\tfrac32 J_*(\rho|_{\widehat C}).
\]
For any measurable $A\subset X$ the projection is given by
\[
 \begin{aligned}
 \rho^+(\pi^{-1} A)
   &=\tfrac32 \rho\{(x,n):x\in C,\ r x\in A\}\\
   &=\tfrac32 \eta(C\cap r^{-1}A)=\eta(A).
 \end{aligned}
\]
In particular $\rho^+$ has total mass one.  Here the event defining
the restriction to starts depends only on the raw row.  This is why
the first equality of \eqref{eq:lg-decor-law} suffices even though
the new stack in $Jp$ depends on both components of $p$.

To prove invariance, denote the next start by $Rp$
for $p\in\widehat C$.  It is $Tp$ if $Tp\in\widehat C$ and $T^2p$
otherwise, almost surely.  The reader advances by one run and the
letter at the new start is the opposite one.  The cocycle holds at
$r x$ for $\rho|_{\widehat C}$-almost every $p$, by the projection
just computed.  Hence the change of $H(r x)$ is odd as well, leaving
$b(x)$ unchanged.  It follows that
\[
 J(Rp)=T(Jp)\quad\text{for $\rho|_{\widehat C}$-almost every $p$}.
\]

Here is a direct return calculation which keeps the stack in the test
function.  For bounded measurable $\phi$ on $\mathcal Y$, set
$U=\mathbf 1_{\widehat C}\phi$ and
$W=\mathbf 1_{\widehat C^c}(\phi\circ T)$.  Almost everywhere,
\[
 \mathbf 1_{\widehat C}(p)\phi(Rp)
    = U(Tp)+W(Tp)-W(p),
\]
where the left side is taken as zero off $\widehat C$.  Indeed,
at a start the first two terms on the right select $\phi(Tp)$ or
$\phi(T^2p)$ according to the length.  Off the starts, $Tp$ is a
start because a run cannot have length three, and the terms cancel.
Integrating by \eqref{eq:lg-decor-law} proves preservation of
$\rho|_{\widehat C}$ under the return.  Applying this to $\phi=g\circ J$
and using $JR=TJ$ gives
\[
 \begin{aligned}
 \int g\circ T\,d\rho^+
   &=\tfrac32\int_{\widehat C} g(TJp)\,d\rho(p)
     =\tfrac32\int_{\widehat C} g(JRp)\,d\rho(p)\\
   &=\tfrac32\int_{\widehat C} g(Jp)\,d\rho(p)
     =\int g\,d\rho^+ .
 \end{aligned}
\]
Thus $T_*\rho^+=\rho^+$.  Starting with $\rho_0$ and defining
$\rho_{i+1}=\rho_i^+$, induction gives \eqref{eq:lg-decor-law} for
every $\rho_i$.  The stack at level $i$ is supported on
$\{0,\ldots,2^i-1\}$ since it begins at zero and each ascent takes
$n$ to $2n+b$ for a bit $b$.

We shall also need the sum over a complete child run.  For a bounded
measurable $\phi$ define
\[
 (\mathcal R\phi)(y,m)=\sum_{j=0}^{y(0)-1}\phi(T^jJ^{\downarrow}(y,m)).
\]
Put $V=\mathbf 1_{\widehat C^c}\phi$.  The inverse identity $J^{\downarrow}Jp=p$
at a start gives
\[
 \mathbf 1_{\widehat C}(p)(\mathcal R\phi)(Jp)
      =\phi(p)+V(Tp)-V(p) \quad\text{$\rho$-almost everywhere}.
\]
The second letter contributes precisely when the next site is inside
the run.  At a non-start the right side vanishes.  Integration yields
\begin{equation}\label{eq:lg-complete-run-sum}
 \int \mathcal R\phi\,d\rho^+=\tfrac32\int\phi\,d\rho .
\end{equation}

\subsection{One corrected edge}

For $P\ge1$ give the decorated row a grid digit $0\le u<P$.  Write
$\Gamma_P(\rho)$ for the law of $(x,n,u)$ obtained by drawing
$(x,n)$ with law $\rho$ and adjoining a uniform digit independently.
For a bounded measurable test $g$ write
\[
 G_Pg(x,n)=\sum_{u=0}^{P-1}g(x,n,u),\qquad
 \int g\,d\Gamma_P(\rho)=\frac1P\int G_Pg\,d\rho .
\]
Indeed $\Gamma_P(\rho)$ is the average of the $P$ pushforwards by
the embeddings $(x,n)\mapsto(x,n,u)$.  Integrating against each
pushforward and exchanging a finite sum with an integral gives the
displayed identity.  Only this new digit is sampled independently.
In particular the choice of the first letter of an expansion still
depends on the parent row and its stack.

Fix $k\ge1$.  The parent has period $3k$ and the child has period
$2k$.  A single parent letter occupies $3k$ ticks, whereas its
expanded run occupies either $2k$ or $4k$.  An origin placed at the
start of both rows would therefore assign different lengths to
corresponding intervals.  To correct this, place the parent origin
at a signed offset $c_k(y)$ from the corresponding run start in child
ticks.  The next parent origin will be at $2k\,y(0)+c_k(Sy)$ in the
same child coordinates.  The desired spacing is equivalent to
\[
 c_k(Sy)-c_k(y)=3k-2k\,y(0)=-k f(y).
\]
The cocycle supplies the solution $c_k(y)=-kH(y)$.  Its integrality
is essential here, as each endpoint has to be a grid tick.

Given $(y,m,u)$ on the parent grid, set $b=[m]_2$ and
$n=\lfloor m/2\rfloor$.  Define the descent $D_k$ by Euclidean division
\begin{equation}\label{eq:lg-grid-descent}
 \begin{aligned}
 u-kH(y)&=2kq+w,\qquad 0\le w<2k,\\
 D_k(y,m,u)&=(S^q E_b(y),n,w).
 \end{aligned}
\end{equation}
In particular $q$ is the floor of the signed quotient, and can be
negative even at digit zero.  The map is measurable since the shift
is fixed on each of the countably many measurable branches indexed by
$q$.  For instance, for $u=0$ and $H(y)=1$ the corrected coordinate
is $-k$.  This places the origin at digit $k$ in the preceding child
letter, so $q=-1$ and $w=k$.  The use of a bilateral expansion lets
the same rule handle all such negative offsets.

\begin{lemma}\label{lem:lg-grid-edge}
For every probability $\rho$ satisfying \eqref{eq:lg-decor-law} and
every $k\ge1$,
\[
 (D_k)_*\Gamma_{3k}(\rho^+)=\Gamma_{2k}(\rho).
\]
\end{lemma}

\begin{proof}
Take any bounded measurable real test $g$ on the child grid and use
$\|g\|_\infty$ for its pointwise supremum in absolute value.  For
$p=(y,m)$ write $J^{\downarrow}(p)=(x,n)$.  Extend the test along the entire
expanded row by putting, for $j\in\mathbb Z$,
\[
 w_p(j)=g\bigl(S^{\lfloor j/(2k)\rfloor}x,n,[j]_{2k}\bigr).
\]
The signed primitive of this sequence is
\[
 F_p(t)=
 \begin{cases}
 \displaystyle\sum_{j=0}^{t-1}w_p(j),&t\ge0,\\[4pt]
 \displaystyle-\sum_{j=t}^{-1}w_p(j),&t<0 .
 \end{cases}
\]
Thus $F_p(0)=0$ and $F_p(t+1)-F_p(t)=w_p(t)$ for every integer
$t$, including $-1$.  Writing $c_k(p)=c_k(\pi p)$ for the offset already chosen, form the
boundary sum
\[
 c_k(p)=-kH(y),\qquad Z(p)=F_p(c_k(p)).
\]
For each fixed endpoint the sum is a finite combination of measurable
functions.  Splitting according to the integer $c_k(p)$ proves that
$Z$ is a finite measurable function.  Its number of summands can be
as large as $k|H(y)|$, for which we have no first-moment estimate.

For $\rho^+$-almost every $p$ the cocycle holds at $y$ by the
projection identity.  Set $N=2k\,y(0)$.  The stack is unchanged by
$T$, so \eqref{eq:lg-expand-shift} gives
$w_{Tp}(j)=w_p(N+j)$.  In detail, write $j=2k\ell+w$ with
$0\le w<2k$.  Adding $N$ preserves this remainder and replaces
$\ell$ by $\ell+y(0)$.  Evaluating the original test at this new
quotient has exactly the effect of expanding the shifted row and
then shifting the expansion by $\ell$.  The calculation applies
also when $\ell<0$.  The two sides of
\[
 F_{Tp}(t)=F_p(N+t)-F_p(N)
\]
have equal increments and vanish at $t=0$, proving equality also for
negative $t$.  At the same point the cocycle gives
\[
 N+c_k(Tp)=2k\,y(0)-kH(Sy)=3k-kH(y)=3k+c_k(p).
\]
Consequently the change of the boundary sum is exactly
\begin{equation}\label{eq:lg-grid-flux}
 \begin{aligned}
 Z(Tp)-Z(p)
   &= F_p(c_k(p)+3k)-F_p(c_k(p))-F_p(N)\\
   &= \sum_{u=0}^{3k-1}w_p(c_k(p)+u)-\sum_{j=0}^{N-1}w_p(j)\\
   &= G_{3k}(g\circ D_k)(p)-\mathcal R(G_{2k}g)(p).
 \end{aligned}
\end{equation}
Indeed, the first sum uses exactly the quotient and remainder in
\eqref{eq:lg-grid-descent}.  In the second sum the decomposition
$j=2k\ell+w$, $0\le w<2k$, groups the terms into $y(0)$ complete
child grids, one at each of the successive letters of the first run.
In particular,
\[
 |Z(Tp)-Z(p)|\le (3k+2k\,y(0))\|g\|_\infty
                   \le 7k\|g\|_\infty .
\]

We justify cancellation of the two boundary terms together.  On a
probability space with a measure-preserving map $T$, suppose $Z$ is
finite and measurable and $|Z\circ T-Z|$ has an integrable majorant.
For integers $a\ge1$, put $Z_a=\max(-a,\min(a,Z))$.  Invariance gives
$\int (Z_a\circ T-Z_a)=0$ since $Z_a$ is bounded.  Clipping the two
values at the same height is a $1$-Lipschitz operation, so
\[
 |Z_a\circ T-Z_a|\le |Z\circ T-Z|.
\]
At each point both values are eventually unchanged by clipping.
Dominated convergence therefore gives $\int (Z\circ T-Z)=0$.
We apply this argument to $(\mathcal Y,\rho^+,T)$ using the constant
majorant just obtained.  This step uses the invariance of the entire
decorated parent law.

Both finite sums in the last line of \eqref{eq:lg-grid-flux} are
bounded.  Integrating their difference and using
\eqref{eq:lg-complete-run-sum} now gives
\[
 \begin{aligned}
 \int g\circ D_k\,d\Gamma_{3k}(\rho^+)
   &=\frac1{3k}\int \mathcal R(G_{2k}g)\,d\rho^+\\
   &=\frac1{3k}\,\frac32\int G_{2k}g\,d\rho
     =\int g\,d\Gamma_{2k}(\rho).
 \end{aligned}
\]
Taking indicators proves the asserted identity of laws.  For example,
take a measurable event $A$ on decorated rows and specify one
particular output digit $w$.  The probability of obtaining a row
and stack in $A$ together with this digit is $\rho(A)/(2k)$.  Thus
the child digit has exactly the uniform distribution required to
apply the next edge, even jointly with the remaining stack.  This
conclusion comes from the integral identity and does not require
the descent to be one-to-one.
\end{proof}

\subsection{Moving the origin through the tower}

On a grid of period $P$, a physical displacement of $d$ ticks, for
an integer $d\ge0$, acts by
\[
 M_{P,d}(x,n,u)=(S^s x,n,u'),\qquad
 u+d=Ps+u',\quad 0\le u'<P .
\]
For every fixed $u$, the exponent $s=s(u)$ is a deterministic
nonnegative integer.  Under $\Gamma_P(\rho)$ the raw row after the
displacement has law $\eta$.  In fact, for any measurable $A\subset X$,
the probability of seeing a row in $A$ is
\[
 \frac1P\sum_{u=0}^{P-1}\rho\{(x,n):S^{s(u)}x\in A\}
    =\frac1P\sum_{u=0}^{P-1}\eta(S^{-s(u)}A)=\eta(A).
\]
We used \eqref{eq:lg-decor-law} for the first equality and shift
invariance of $\eta$ for the second.  This calculation averages over
the initial digit without conditioning on the stack.

We check that the same displacement can be used on both sides of a
corrected edge.  Suppose $y\in X_*$ and write
$u+d=3ks+u'$ with $0\le u'<3k$.  Since $s\ge0$, iteration of
\eqref{eq:lg-expand-shift} and summation of the cocycle give
\[
 E_b(S^s y)=S^{A_y(s)}E_b(y),\qquad
 H(S^s y)-H(y)=2A_y(s)-3s.
\]
Let $(q,w)$ be the pair in \eqref{eq:lg-grid-descent}, and let
$(q',w')$ be the corresponding pair for $(S^s y,m,u')$.
Substitution gives
\[
 \begin{aligned}
 2kq'+w' &= u+d-3ks-kH(S^s y)\\
         &= 2kq+w+d-2kA_y(s),\\
 w+d     &= 2k\bigl(A_y(s)+q'-q\bigr)+w'.
 \end{aligned}
\]
The last line is the Euclidean division of $w+d$, because
$0\le w'<2k$.  The shift applied to the original expansion on either
route is therefore $A_y(s)+q'$.  Both routes discard exactly the
same bit.  We have proved
\begin{equation}\label{eq:lg-grid-commutation}
 D_k M_{3k,d}(y,m,u)=M_{2k,d} D_k(y,m,u).
\end{equation}
We used $d\ge0$ to iterate the cocycle forwards from $y$.  Both
recentering quotients $q$ and $q'$ may have either sign.

Fix an integer height $h\ge1$ and index the levels from bottom to top.
Write
\[
 P_i=3^i2^{h-i}\quad(0\le i\le h),\qquad
 k_i=3^i2^{h-i-1}\quad(0\le i<h).
\]
Then $P_{i+1}=3k_i$ and $P_i=2k_i$.  The law at level $i$ is
$\Gamma_{P_i}(\rho_i)$.  In particular, the probability on the
common space of starting points is
\[
 \lambda_h=\Gamma_{3^h}(\rho_h).
\]
A starting point includes a top row, a stack and an initial digit.
At each lower level all three coordinates will be functions of this
one random point.

\begin{lemma}\label{lem:lg-grid-tower}
For each $v\in\{0,\ldots,3^h-1\}$ put $d_v=2^h v$.  On the common
probability space with law $\lambda_h$ there are measurable rows
$x_i^{(v)}\in X$, digits $0\le u_i^{(v)}<P_i$, and a single family of
direction bits $b_i\in\{0,1\}$ common to all paths.  For each fixed
$i,v$ the row $x_i^{(v)}$ has law $\eta$.  Simultaneously for all
$v$ and all levels, on a single conull event the following hold.
\begin{enumerate}
 \item For $0\le i<h$ the path satisfies
 \begin{equation}\label{eq:lg-grid-path}
 \begin{aligned}
 u_{i+1}^{(v)}-k_iH(x_{i+1}^{(v)})
     &=2k_i q_i^{(v)}+u_i^{(v)},\\
 x_i^{(v)}
     &=S^{q_i^{(v)}} E_{b_i}(x_{i+1}^{(v)})
 \end{aligned}
 \end{equation}
 with signed integers $q_i^{(v)}$.
 \item All bottom digits are $u_0^{(0)}$, and
 $x_0^{(v)}=S^v x_0^{(0)}$.  The top digits
 $u_h^{(v)}=[u_h^{(0)}+2^h v]_{3^h}$ are pairwise distinct.
 \item Each $x_i^{(v)}$ belongs to $X_*$.  In particular every
 centered window of every top row occurs as an actual factor of
 $K$, and the cocycle holds at all integer translates of every row.
\end{enumerate}
\end{lemma}

\begin{proof}
Start with a sample $t$ of law $\lambda_h$.  Put $p_h(t)=t$ and
construct the undisturbed path by
\[
 p_i(t)=D_{k_i}p_{i+1}(t)\quad (i=h-1,\ldots,0).
\]
Induction downwards using Lemma~\ref{lem:lg-grid-edge} shows that
$p_i$ has law $\Gamma_{P_i}(\rho_i)$.  Indeed, the induction
hypothesis supplies $\Gamma_{3k_i}(\rho_i^+)$ at level $i+1$,
and the lemma gives $\Gamma_{2k_i}(\rho_i)$ one step lower.
This use of the lemma needs the joint distribution of the row,
the stack and the digit at each step.  Knowing the row marginal
alone would leave the choice of phase at the following edge
undetermined.

Write $p_i=(x_i,n_i,u_i)$, suppressing the dependence on $t$.
Define the bits and the displaced paths by
\[
 b_i=[n_{i+1}]_2,\qquad
 (x_i^{(v)},n_i,u_i^{(v)})=M_{P_i,d_v}p_i .
\]
All maps used here are measurable, and the stack is unchanged by
each move.  The fixed-digit calculation preceding
\eqref{eq:lg-grid-commutation} gives the required marginal at every
$i,v$.  These are individual distribution statements on a common
space.  They require no independence among the paths or levels.

Since $X_*$ has full $\eta$-measure, the finitely many events
$x_i\in X_*$ hold simultaneously almost surely.  On their intersection
each displaced row is an integer translate of such an $x_i$.  Hence
it too belongs to $X_*$, even though the shift depends on the
sample.  In particular all signed translates that occur when
recentering satisfy the required cocycle.  The factor assertion
follows from membership in $X_K$ by taking the window around the
origin and using the defining actual occurrences of that window.
For each edge we can now apply \eqref{eq:lg-grid-commutation} at
$p_{i+1}$ with $d=d_v$, proving \eqref{eq:lg-grid-path} for the
same choice of $b_i$ throughout.  Equivalently, moving the initial
top point and descending gives the same path as descending first
and moving the resulting point at every level.  In the latter
description the stack at a given level is visibly the same for
all displacements, whereas the first letter of an expansion can
change through the value of $H$ on the displaced parent.

Finally $P_0=2^h$, so the displacement adds exactly $v$ whole bottom
periods.  At the top $P_h=3^h$, and equality of the digits for
$v,v'$ would give $3^h\mid 2^h(v-v')$.  Coprimality forces
$3^h\mid(v-v')$ and the prescribed range gives $v=v'$.  This proves
all assertions on the same conull event.
\end{proof}

\section{Local prediction, finite coding, and the contradiction}
\label{sec:lg-coding}

Continue under the assumption that the logarithmic limit fails.  Keep
the law \(\eta\) on \(X=\{1,2\}^{\mathbb Z}\) and the integer potential
\(H\) from Lemmas~\ref{lem:lg-law} and~\ref{lem:lg-potential}.
We use two features of
Lemma~\ref{lem:lg-grid-tower} separately.  For each displacement and
each level the row has law \(\eta\), which will control the cost of a
record.  For a fixed starting point the displacements share the
direction bits and the bottom digit, which will make the records
distinguish the displacements.  The starting point will be chosen
after averaging the costs.

\subsection{One predictor for all heights}

For \(m\geq0\) write \(W_m(x)=x[-m,m]=(x(-m),\ldots,x(m))\).  We wish to
recover \(H(x)\) from a window of fixed radius, sending an extra
integer whenever this recovery fails.  Since large integers will cost
more to send, the relevant error is the integral of the logarithmic
weight over the set of mistakes.  Put
\[
 Y(x)=\log(2+|H(x)|),\qquad
 \nu_Y(A)=\int_A Y\,d\eta .
\]
The logarithmic integrability of \(H\) makes \(\nu_Y\) a finite measure.

\begin{lemma}\label{lem:lg-predictor}
There are a nonnegative integer \(R\) and a measurable function
\(g\colon X\to\mathbb Z\), determined by \(W_R\), such that
\begin{equation}\label{eq:lg-missed}
 \int_{\{g\ne H\}}Y\,d\eta\leq \frac{1}{192}.
\end{equation}
\end{lemma}

\begin{proof}
Let \(\mathcal A\) be the algebra of events whose membership is
determined by finitely many coordinates.  It generates the Borel
sets of \(X\).  Every Borel set \(A\) admits approximations
\(C\in\mathcal A\) with \(\nu_Y(A\mathbin{\triangle} C)\) arbitrarily
small.  Indeed, the class of sets with this property contains
\(\mathcal A\), is closed under complements, and is closed under
finite unions by subadditivity of the errors.  For a countable union,
the increasing sequence of finite partial unions approximates the
whole union in \(\nu_Y\)-measure by finiteness of \(\nu_Y\).  Approximating
one such partial union proves closure under countable unions.

Choose an integer \(J\geq0\) with \(\nu_Y\{|H|>J\}<1/384\).
This is possible by continuity from above, since \(H(x)\) is a finite
integer for every \(x\).  For each integer
\(-J\leq j\leq J\) choose \(C_j\in\mathcal A\) approximating
\(\{H=j\}\) so that the sum of the \(2J+1\) errors is less than
\(1/384\).  The cylinders \(C_j\) may overlap.  Take \(g(x)\)
to be the least \(j\) for which \(x\in C_j\),
with value zero if there is no such \(j\).  Outside the union of the
symmetric differences, a point with \(|H(x)|\leq J\) lies in exactly
one of these sets, namely \(C_{H(x)}\).  The mismatch set therefore
has \(\nu_Y\)-measure at most \(1/192\).  The union of the coordinate
sets used for the \(C_j\) is finite, so it lies in \([-R,R]\) for
some \(R\).  This gives the required window and measurability.
\end{proof}

Fix \(g\) and \(R\) from now on.  The predictor can be regarded as a
table on the \(2^{2R+1}\) possible windows.  The same table will be
used for every record, so the number of entries in it and the sizes
of the integers appearing in it do not enter the count.  In
particular, a mistake will be corrected by specifying the actual
value of \(H\) directly.  This makes the cost estimate independent
of how far the prediction lies from that value.

For every positive integer \(n\) put
\begin{equation}\label{eq:lg-parameters}
 h=256n,\qquad U=2^n,\qquad m_i=R+i(U+3)\quad(0\leq i\leq h).
\end{equation}
The exponential cutoff \(U\) controls both the size of the window
needed for decoding and the probability of seeing an exceptionally
large shift.  Indeed, for \(A_n=\{x:|H(x)|>2^n\}\) we have
\(Y\geq n\log 2\) on \(A_n\).  Hence
\begin{equation}\label{eq:lg-tail}
 0\leq 256n\,\eta(A_n)
 \leq \frac{256}{\log 2}\int_{A_n}Y\,d\eta
 \longrightarrow 0 .
\end{equation}
Here \(A_n\) decreases to the empty set and \(\nu_Y\) is finite.  The
integral over the shrinking tail is essential for obtaining a bound
that tends to zero after multiplication by the height.

\subsection{Corrections and a common starting point}

If the true value is \(w\in\mathbb Z\) and its prediction is
\(a\in\mathbb Z\), define the correction symbol and its cost by
\[
 z(w,a)=
 \begin{cases}
  0& w=a,\\
  w& w\ne a,\ w<0,\\
  w+1& w\ne a,\ w\geq0,
 \end{cases}
 \qquad
 c(z)=
 \begin{cases}
  0&z=0,\\
  \log 16+2\log(1+|z|)& z\ne0.
 \end{cases}
\]
For fixed \(a\) the symbol determines \(w\).  A negative symbol is
read unchanged, a positive one is decreased by one, and a zero
instructs us to use \(a\).  In particular, a missed prediction of
the value zero is recorded as \(1\).  On a mistake,
\(1+|z(w,a)|\leq 2+|w|\) and \(16\leq(2+|w|)^4\).  Taking logarithms
gives
\begin{equation}\label{eq:lg-symbol-cost}
 c\bigl(z(H(x),g(x))\bigr)
 \leq 6Y(x)\mathbf{1}_{\{g\ne H\}}(x).
\end{equation}

At a query of the row \(x\), use the nonnegative score
\[
 Q_n(x)=h\mathbf{1}_{A_n}(x)
       +48Y(x)\mathbf{1}_{\{g\ne H\}}(x).
\]
The score dominates eight times the correction cost by
\eqref{eq:lg-symbol-cost}.  It is at least \(h\) whenever
\(|H(x)|>U\), even at a correct prediction.  The two terms serve
different purposes.  The first will give a deterministic bound on
every signed recentering quotient in the selected paths. For the second we need only a
bound on the sum along each selected path, which allows occasional
large corrections.  By \eqref{eq:lg-missed} and
\eqref{eq:lg-tail} there is an \(n_0\geq1\) such that, for every
\(n\geq n_0\),
\begin{equation}\label{eq:lg-score}
 \int_X Q_n\,d\eta
 \leq \frac14+\frac{48}{192}=\frac12.
\end{equation}

Fix any such \(n\).  Write \(\mathcal D_h=\{0,\ldots,3^h-1\}\).
For a top point \(t\) with law \(\lambda_h\), let
\(x_i^{(v)}(t)\) and \(u_i^{(v)}(t)\) be the row and digit at
level \(i\) after displacement \(2^h v\), as in
Lemma~\ref{lem:lg-grid-tower}.  The query on the edge from \(i+1\)
to \(i\) is made at the parent row.  Define the total score of
the path by
\[
 \sigma_v(t)=\sum_{i=0}^{h-1}Q_n\bigl(x_{i+1}^{(v)}(t)\bigr).
\]
Each summand is integrable with respect to \(\lambda_h\) and has
integral \(\int Q_n\,d\eta\).  Summing the marginal identities gives
\[
 \int \sum_{v\in\mathcal D_h}\sigma_v(t)\,d\lambda_h(t)
 =3^h h\int_X Q_n\,d\eta\leq 3^h h/2 .
\]
Choose a single \(t\) in the full-measure event of the tower lemma
at which the sum is at most \(3^h h/2\).  Such a point exists, since
a strict excess throughout that event would give a strictly larger
integral.  At this point the paths satisfy \eqref{eq:lg-grid-path}
and every row belongs to \(X_*\) from \eqref{eq:lg-core}.  The
direction bits are now fixed by \(t\).  We used the distribution
of the queries only before making this choice, so we need no
assertion about their laws conditional on those bits.

Put \(V=\{v\in\mathcal D_h:\sigma_v(t)<h\}\) and henceforth suppress the
chosen \(t\) in the notation for rows and digits.
Every excluded displacement contributes at least \(h\), so
\begin{equation}\label{eq:lg-half}
 h(3^h-|V|)\leq 3^h h/2,\qquad |V|\geq 3^h/2.
\end{equation}
For \(v\in V\) write \(w_i^{(v)}=H(x_{i+1}^{(v)})\) and
\(z_i^{(v)}=z(w_i^{(v)},g(x_{i+1}^{(v)}))\).  Nonnegativity of
every summand and the two score bounds imply
\begin{equation}\label{eq:lg-cheap}
 |w_i^{(v)}|\leq U,\qquad |z_i^{(v)}|\leq U+1,\qquad
 \sum_{i=0}^{h-1}c(z_i^{(v)})\leq h/8 .
\end{equation}
The strict cutoff on \(\sigma_v\) rules out even one oversized query.
Thus the same set \(V\) satisfies both the size and the cost
conditions.  This use of the marginal laws requires no independence
between levels or between displacements.  Averaging over displacements
also avoids an estimate for the probability that all \(3^h\) paths
simultaneously meet a tail bound.

\subsection{Decoding the displacement}

On an edge suppress \(i,v\), and put \(k=k_i\), \(u=u_{i+1}^{(v)}\),
\(u'=u_i^{(v)}\), \(w=w_i^{(v)}\), and \(q=q_i^{(v)}\).  The
corrected division reads
\[
 u-kw=2kq+u',\qquad 0\leq u<3k,\qquad 0\leq u'<2k .
\]
Write \(-w=2a+r\) with \(a=\lfloor-w/2\rfloor\) and \(r\in\{0,1\}\).
Since \(0\leq u+kr<4k\), the quotient is given by
\begin{equation}\label{eq:lg-bit}
 q=a+\beta,\qquad
 \beta=\left\lfloor\frac{u+kr}{2k}\right\rfloor\in\{0,1\}.
\end{equation}
Indeed, \(u-kw=2ka+(u+kr)\), so division of \(u+kr\) by \(2k\)
leaves exactly the remainder \(u'\).  This calculation applies
also when \(u-kw\) is negative.  It gives
\(|q|\leq\lceil |w|/2\rceil+1\leq U+3\)
on the selected paths.  Storing the bit \(\beta_i^{(v)}\) therefore
suffices to recover the signed quotient once \(w_i^{(v)}\) is known.

Let \(\mathcal F_K(m)\) be the set of length \(m\) factors
\((K_j,\ldots,K_{j+m-1})\) with \(j\geq0\), and put
\(p_K(m)=|\mathcal F_K(m)|\).  Since the displaced top rows lie
in \(X_K\), each \(W_{m_h}(x_h^{(v)})\) belongs to
\(\mathcal F_K(2m_h+1)\).  More explicitly, the defining block
condition for \(X_K\) gives a center \(j\geq m_h\) at which this
window occurs in \(K\).  Its starting index \(j-m_h\) is
nonnegative, so the auxiliary extension to negative positions adds
no words to the dictionary.  Our record is
\begin{equation}\label{eq:lg-record}
 v\longmapsto
 \left(W_{m_h}(x_h^{(v)}),\
       (\beta_i^{(v)})_{0\leq i<h},\
       (z_i^{(v)})_{0\leq i<h}\right).
\end{equation}

\begin{lemma}\label{lem:lg-decoding}
For the chosen top point the map \eqref{eq:lg-record} is injective
on \(V\).
\end{lemma}

\begin{proof}
Suppose that two records agree.  Starting with the identical windows
at level \(h\), we descend one edge at a time.  If the parent windows
of radius \(m_{i+1}\) agree, their radius \(R\) subwindows agree.
They yield the same prediction.  The common correction symbol then
gives the same value \(w_i\) in the two paths, and the common bit
gives the same quotient \(q_i\) by \eqref{eq:lg-bit}.

To see how much of the child row is determined, recall that the
expansion \(E_{b_i}\) has initial binary phase \([b_i+w_i]_2\).
The direction \(b_i\) is common to all displacements of \(t\).
With equal initial phases, equal parent windows of radius \(m\)
yield equal expanded windows of radius \(m\) about the start of
run zero.  Indeed, the runs numbered \(0,\ldots,m\) cover positions
\(0,\ldots,m\), since every run has length at least one.
The runs numbered \(-1,\ldots,-m\) likewise cover the \(m\)
positions immediately to the left.  The lengths on both sides and
the alternating letters are fixed by the window and the phase.

The child row is obtained from this expansion by the shift \(S^{q_i}\).
For \(|j|\leq m_i\) we have
\[
 |j+q_i|\leq m_i+U+3=m_{i+1}.
\]
Thus the child windows agree at the required radius \(m_i\).  This
proves the descending induction and recovers common values of
\(w_i,q_i\) on every edge without first knowing any parent digit.

Now work upwards.  The bottom digit is common because the displacement
\(2^h v\) is a multiple of the bottom period \(2^h\).  The division
identity determines each next digit by
\[
 u_{i+1}=u_i+2k_iq_i+k_iw_i .
\]
Consequently the top digits coincide.  For displacements \(v,v'\)
this says \(2^h(v-v')\equiv0\pmod{3^h}\).  Since \(2^h\) and \(3^h\)
are coprime and \(v,v'\in\mathcal D_h\), we obtain \(v=v'\).
\end{proof}

The direction bits and the bottom digit enter this argument as
fixed data for the chosen point.  There is no factor in the count
for choosing them afresh with each record.  The only binary choices
in \eqref{eq:lg-record} apart from its top word are the \(h\)
quotient bits.

\subsection{Counting the possible top words}

The number of letters in the top window grows exponentially with
\(n\).  A bound that allowed arbitrary binary words of this length
would be too large.  The self-description of \(K\) gives a polynomial
bound for the dictionary of actual factors, including factors that
begin inside a run.

\begin{lemma}\label{lem:lg-actual-factors}
For \(m\geq1\) put \(q_K(m)=3\lfloor(m+4)/4\rfloor\).  Then
\[
 p_K(m)\leq 4p_K(q_K(m)),\qquad p_K(m)\leq 2^{23}m^{12}.
\]
\end{lemma}

\begin{proof}
Each run of \(K\) has length at most two, so every three consecutive
letters contain a two and have sum at least four.  Applying this to
successive triples of run lengths gives
\[
 T(a+3s)-T(a)=\sum_{j=0}^{3s-1}K_{a+j}\geq 4s
 \qquad(a,s\geq0).
\]
Let a length \(m\) word begin at position \(x\) in run \(a=A(x)\),
and write \(x=T(a)+r\) with \(r\in\{0,1\}\).  Taking
\(s=\lfloor(m+4)/4\rfloor=\lceil(m+1)/4\rceil\), we have
\[
 T(a+q_K(m))\geq T(a)+m+1\geq x+m .
\]
Thus the consecutive runs starting at \(a\) and having lengths
\(K_a,\ldots,K_{a+q_K(m)-1}\) cover all the required positions.
The list of lengths is itself a factor of \(K\).  Its alternating
expansion begins with the letter \(1+(a\bmod 2)\).  After expanding
the list, delete the first \(r\) letters and take the next \(m\).
This reconstructs the given word from the list and the two bits
\(a\bmod2,r\).  Choose one occurrence of each distinct factor of
length \(m\).  Two of the resulting triples that agree would yield
identical expanded strings with the same initial deletion, hence
the same factor.  There are at most four choices of the two bits
per parent factor.  This gives the first inequality without any
assumption on the frequency or recurrence of a factor.

For \(1\leq m<24\) the bound \(p_K(m)\leq 2^m\) suffices.  For
\(m\geq24\),
\[
 1\leq q_K(m)\leq 3m/4+3\leq 7m/8<m .
\]
By strong induction, the recurrence therefore gives
\[
 p_K(m)\leq 4\cdot 2^{23}q_K(m)^{12}
 \leq 2^{23}m^{12}\cdot4(7/8)^{12}
 \leq 2^{23}m^{12},
\]
where \(4\cdot 7^{12}<8^{12}\).
\end{proof}

At the radius in \eqref{eq:lg-parameters} we have
\[
 2m_h+1=2R+1+512n\,2^n+1536n
 \leq (2R+2049)n\,2^n
 \quad(n\geq1).
\]
Using \(n\leq 2^n\) and Lemma~\ref{lem:lg-actual-factors} we obtain
\begin{equation}\label{eq:lg-dictionary}
 p_K\bigl(2[R+256n(2^n+3)]+1\bigr)
 \leq C_R\,2^{24n},\qquad C_R=2^{23}(2R+2049)^{12}.
\end{equation}
In particular, the only dependence on the predictor in this bound
is through its fixed radius.

\subsection{The finite contradiction}

We collect the consequences of the assumed obstruction in a form
that involves only finite sets at each height.  For a nonnegative
integer \(B\) write \(\mathcal Z_B=\{-B,\ldots,B\}\).

\begin{lemma}[Finite coding consequence]\label{lem:lg-certificate}
If \eqref{eq:lg-obstruction} holds, there are fixed integers
\(R\geq0\) and \(n_0\geq1\) such that for every \(n\geq n_0\)
the following holds.  With the parameters in \eqref{eq:lg-parameters},
the dictionary \(\mathcal F_K(2m_h+1)\) has at most \(C_R2^{24n}\)
elements.  There are a subset \(V\subseteq\mathcal D_h\) with
\(2|V|\geq3^h\) and an injection
\[
 V\ \longrightarrow\
 \mathcal F_K(2m_h+1)\times\{0,1\}^h\times \mathcal Z_{U+1}^h
\]
such that the integer component \((z_i)_{i=0}^{h-1}\) of every
image point satisfies \(\sum_{i=0}^{h-1}c(z_i)\leq h/8\).
\end{lemma}

\begin{proof}
Choose \(R\) once by Lemma~\ref{lem:lg-predictor} and \(n_0\)
by \eqref{eq:lg-score}.  For any \(n\geq n_0\) take the common
point and subset from \eqref{eq:lg-half}.  The map
\eqref{eq:lg-record} is injective by Lemma~\ref{lem:lg-decoding},
its last component satisfies \eqref{eq:lg-cheap}, and
\eqref{eq:lg-dictionary} bounds the size of the dictionary.
\end{proof}

It remains to show that these finite sets cannot exist for arbitrarily
large \(n\) at the same \(R\).  A direct count of \(\mathcal Z_{U+1}^h\)
would discard the bound on the sum of the costs.  Instead, give
each correction symbol weight \(\omega(z)=\exp(-c(z))\).
The zero symbol has
weight one.  For each positive integer \(j\), the two symbols
of absolute value \(j\) contribute
\[
 \omega(j)+\omega(-j)
 =\frac{1}{8(j+1)^2}
 \leq\frac18\left(\frac1j-\frac1{j+1}\right).
\]
The sum telescopes, giving for every integer \(B\geq0\)
\[
 \sum_{z=-B}^{B}\omega(z)
 \leq \frac98-\frac{1}{8(B+1)}\leq\frac98 .
\]
For a fixed top word give each record weight
\(\prod_{i=0}^{h-1}\omega(z_i)\).  We may sum over the full
Cartesian product of the two arrays since all weights are positive.
There are \(2^h\) choices of the binary array.  Expanding the product
of the \(h\) identical one-coordinate sums counts each integer
array exactly once.  Thus the total weight available per word is
\[
 2^h\sum_{(z_i)\in \mathcal Z_{U+1}^h}\prod_{i=0}^{h-1}\omega(z_i)
 =2^h\left(\sum_{z=-U-1}^{U+1}\omega(z)\right)^h
 \leq (9/4)^h .
\]
Every image point of the injection in Lemma~\ref{lem:lg-certificate}
has weight bounded below by
\[
 \exp\left(-\sum_{i=0}^{h-1} c(z_i)\right)
 \geq \exp(-h/8)\geq(7/8)^h,
\]
using \(\exp(-1/8)\geq1-1/8\).  Injectivity allows us to add these lower
bounds for all the selected displacements.  It follows that
\[
 |V|(7/8)^h\leq p_K(2m_h+1)(9/4)^h .
\]
Dividing by \(3^h(7/8)^h\) and using \eqref{eq:lg-dictionary} gives
\begin{equation}\label{eq:lg-count}
 \frac12\leq\frac{|V|}{3^h}
 \leq p_K(2m_h+1)(6/7)^h
 \leq C_R\bigl(2^{24}(6/7)^{256}\bigr)^n .
\end{equation}
Since \(2\cdot6^5<7^5\) and \(256=5\cdot51+1\), the right side is at
most \(C_R\,2^{-27n}\).  This is less than \(1/2\) for all sufficiently
large \(n\).  Although the chosen point and \(V\) may vary with \(n\),
\(C_R\) was fixed before \(n\) was chosen.  We have a contradiction.

The assumption used to construct \(\eta\) and \(H\) was precisely the
failure of the logarithmic assertion, in the form
\eqref{eq:lg-obstruction}.  We have ruled out that obstruction,
including the possibility of a different prefix cutoff for every
length in its unbounded set.  By \eqref{eq:lg-quantifiers} we conclude
\[
 \lim_{L\to\infty}\ \limsup_{N\to\infty}
 \frac1{LN}\sum_{\ell=1}^{L}\sum_{i=0}^{N-1}
 \log\bigl(2+|D(i+\ell)-D(i)|\bigr)=+\infty .
\]
The height parameter \(n\) served only in the finite contradiction.
The outer limit here runs over all positive integer lengths \(L\).

\section{Positive powers and the exact limit contract}
\label{sec:lg-powers}
\begin{corollary}\label{cor:lg-powers}
For every real \(p>0\),
\[
 \lim_{L\to\infty}\limsup_{N\to\infty}
 \frac1{LN}\sum_{\ell=1}^{L}\sum_{i=0}^{N-1}
 |D(i+\ell)-D(i)|^p=+\infty.
\]
For \(p=1\) this is \eqref{eq:intro-first}, with the same word,
starts, lengths and denominator.
\end{corollary}
\begin{proof}
For every \(u\geq0\) and real \(p>0\),
\begin{equation}\label{eq:lg-power-comparison}
 \log(2+u)\leq\log3+\frac{u^p}{p}.
\end{equation}
If \(u\leq1\), use \(\log(2+u)\leq\log3\) and \(u^p\geq0\).
If \(u\geq1\), use \(2+u\leq3u\) and
\(p\log u=\log(u^p)\leq u^p-1\leq u^p\).
The additive constant is needed at zero. Averaging exactly \(LN\)
summands gives, for positive \(L,N\),
\[
 B_{G_0}(L,N)\leq\log3+\frac1p B_{u\mapsto u^p}(L,N).
\]
Given a real threshold \(R\), apply the finite form of
Theorem~\ref{thm:om} at \(\log3+R/p\). The same \(L_0\), and every
corresponding witness \(N\), give \(B_{u\mapsto u^p}(L,N)>R\).
This proves the full outer limit, including \(p=1\).
\end{proof}

For any real-valued \(G\) on the nonnegative integers, the exact finite
statement is
\begin{equation}\label{eq:lg-finite-contract}
 \forall R\in\mathbb R\ \exists L_0\geq1\
 \forall L\geq L_0\ \forall N_0\geq1\
 \exists N\geq N_0:\quad B_G(L,N)>R.
\end{equation}
For fixed \(L\), the sequence in \(N\) is bounded, since it uses only
\(G(0),\ldots,G(L)\). An upper limit greater than \(R\) gives terms
above \(R\) arbitrarily far out. Conversely, the finite statement at
\(R+1\) gives inner upper limits at least \(R+1\) for every sufficiently
large \(L\). This proves both directions of the equivalence. Allowing
\(N_0=0\) is equivalent by replacing it with \(\max(1,N_0)\); the
witness remains positive. No limits are interchanged. The inner lower-limit
version and a critical moment remain unproved here. None of these interval
statements determines whether \(D(n)/n\to0\) or claims a solution to
Keane's half-density question.

\section{Formalization and verification}
\label{sec:lg-formal}
The sequence is the original \texttt{Kolakoski.K}, constructed from the
seed \(122\). Its run identity and uniqueness are proved in
\texttt{KolakoskiCore}. The discrepancy is \texttt{Kolakoski.D};
\texttt{D\_counts} identifies it with the two prefix cardinalities after
conversion to integers. All laws and potentials are constructed inside
the proof, not assumed at the top level.

\begin{samepage}
The main declarations in \texttt{Kolakoski.LogMoments} are
\begin{quote}
\texttt{logarithmic\_divergence},\\
\texttt{positive\_power\_divergence},\\
\texttt{first\_moment\_divergence}.
\end{quote}
\end{samepage}
The first and third have no
mathematical premise; the second takes a real \(p\) and \(0<p\).
\texttt{FinalStatementAudit} displays the summation ranges, \(1/(LN)\),
the inner real \texttt{limsup}, outer \texttt{Tendsto}, all positive
finite quantifiers and the real exponent. The pointwise comparison is
\texttt{log\_le\_affine}; the quantifier equivalence is
\texttt{highPos\_iff\_diverges}. The audit also restates the unchanged
\texttt{T1\_max}, \texttt{boundedDistancePairing} and
\texttt{boundedDistancePairingFamily}.

The acceptance run recompiled all 71 project modules from source with
Lean~4.36.0: 28 frozen baseline modules, three statement and counting
support modules, and 40 new modules including the audit. Fixed external
dependencies were reused from a content-pinned cache; no previously
compiled project module was imported. All 363 requested transitive axiom
reports were confined to \texttt{propext}, \texttt{Classical.choice},
and \texttt{Quot.sound}. There are no \texttt{sorry}, \texttt{admit},
custom axioms or unproved research assumptions in the delivered project.
This is a fresh project replay with one fixed kernel, not a second-kernel
verification. The separate verification package retains sources, dependency fingerprints,
commands, raw compiler logs, axiom reports and a paper--Lean correspondence.
The historical comparisons and literature checks below are expository;
neither main proof imports a Cassaigne--Henry complexity theorem.

\appendix
\section{Two checks on run-length identities}
\label{app:identities}

\paragraph{A second iterate of the run boundary.}
Temporarily use the one-based letters \(a_j=K_{j-1}\).
Run \(j\) has length \(a_j\), carries the symbol
\((3+(-1)^j)/2\), and ends at position \(T(j)\) in this convention.
Summing signs over complete runs gives the first identity of
Hammam~\cite[Proposition~1]{Hammam2018},
\[
 E(T(n))=\sum_{j=1}^n(-1)^j a_j.
\]
Apply this with \(T(n)\) in place of \(n\) and group the resulting
alternating sum by complete runs. The two terms of a run of length
two cancel. A singleton contributes its symbol times the sign at its
last position. Consequently
\[
 E(T^2(n))=
 \sum_{j=1}^n
 \frac{1-(-1)^{a_j}}2\,\frac{3+(-1)^j}{2}\,(-1)^{T(j)} .
\]
The second identity in the cited proposition prints a plus sign in
the first numerator. With that sign the right side at \(n=1\) is
zero, whereas \(E(T^2(1))=-1\). The formula above selects precisely
the singleton runs.

\paragraph{The length of an appended block.}
In Della Corte's block construction~\cite[p.~40,
equations~(26)--(27)]{DellaCorte2021}, let \(u_k=u_{k-1}b_k\) be
the prefix obtained by integrating \(u_{k-1}\). Then
\[
 \frac{|u_k|}{|u_{k-1}|}=1+f_{u_{k-1}}(2),\qquad
 \frac{|b_k|}{|u_{k-1}|}=f_{u_{k-1}}(2),
\]
where \(f_w(2)\) is the proportion of twos in \(w\).
Indeed, \(|u_k|=T(|u_{k-1}|)\). The expression with the extra \(1\)
counts the whole new prefix. For the appended block alone one must
subtract the old prefix length. Both checks follow directly from the
run decomposition in Section~\ref{sec:local}.

\section{Integer estimates in the Lean proof}
\label{app:lean-local}

The formal proof of Section~\ref{sec:local} uses the same parameters
\eqref{eq:lc-scale}--\eqref{eq:lc-parameters}. We describe how it
counts records and compares levels using only integers.

\paragraph{Recovering the run phase.}
It suffices to impose \eqref{eq:lc-flat} on the smaller intervals
\([\alpha_j-R_*,\beta_j+R_*]\). At an exceptional level the last
component of \eqref{eq:lc-record} stores
\(1+(E(t_k(x))\bmod(m+1))\), with zero reserved for the blank.
If two such nonzero entries coincide, their excesses coincide because
they differ by at most \(m\). For two blanks, each small window lies
inside the other large window since the centres differ by less than
\(3^h\). The two stable minima therefore agree. Equal small words
give equal values of \(g_R\), and hence equal excesses in this case
as well. The phase and the next word follow as in the proof of
Lemma~\ref{lem:lc-code}, giving \eqref{eq:lc-divisibility}.

\paragraph{Counting records.}
Set \(p=2^{m+2}\), \(k=h/q^2\), and assign weight \(p\) to a blank
and weight one to each other symbol. The sum of the products of the
weights over all correction strings is \((p+m+1)^h\). A string with
at most \(k\) nonblank symbols has weight at least \(p^{h-k}\).
Since \(4(m+1)\leq p\), the number \(S\) of such strings satisfies
\(4^h S\leq5^h p^k\).
Here \(2R+2\leq k\) and \(4(m+3)\leq q^2\), so
\(2R+2+(m+2)k\leq h/4\).
Including the top word and offsets, the number \(P\) of records
satisfies
\[
 4^h\cdot2P\leq 2^{2R+2+(m+2)k}10^h
 \leq 2^{h/4}10^h<12^h,
\]
where the last step uses \(2\cdot10^4<12^4\).

\paragraph{Comparing levels.}
Set \(w_r=2^r3^{H-r}\) and \(V_i=\sum_{r<H}w_r\#X_{r,i}\).
Iteration of the width estimates from \eqref{eq:lc-clock} gives
\[
 3^H(B-m)\leq w_r \omega_r\leq3^H(B+m),\qquad
 w_{r+d}v_d\leq(m+1)w_r
\]
for the descendant count \(v_d\) of Lemma~\ref{lem:lc-descendants}.
Multiplying the count of exceptional levels in each group by its last
weight \(w_{j+h}\), then summing over groups, gives
\[
 3^H(B-m)H<4(m+1)q^2V_i,\qquad
 \sum_{i<s}V_i\leq H3^H(B+m)m .
\]
The second bound counts at most \(m\) changes per centre. Since
\(H\geq m+1\), we have \(B\geq3m\) and \(B+m\leq2(B-m)\).
The two bounds contradict \(s=8m(m+1)q^2\).

\paragraph{Prefix counts.}
A triple \((j,k,u)\) with \(u=T^j(a)-R_*+k\) recovers its root as
\(A^j(u+R_*-k)\). Put \(P_0=(H+1)(L+1)\). For every \(N\),
\[
 N<2^H P_0 C_{m,L}(N)+2^H(R_*+1)+L .
\]
Indeed, otherwise the first \(P_0 C_{m,L}(N)+1\) roots from \(R_*\)
onwards all arise from at most \(P_0 C_{m,L}(N)\) triples.
Using \(C_{m,L}(N)\leq C_{M,L}(N)\) gives \eqref{eq:lc-density}.
For Corollary~\ref{cor:pairing}, an involution exchanges each matched pair
and fixes unmatched sites. For a matching chosen separately on each
prefix, extend that involution by the identity outside the prefix.

\section*{Use of artificial intelligence}
OpenAI's ChatGPT Pro assisted with mathematical exploration, literature
checking, proof drafting, Lean development, debugging and manuscript
preparation. Agent judgments and finite sanity checks are not proof
certificates. The formal conclusions were checked by a fresh project
replay in Lean~4.36.0 and a transitive axiom audit.
No independent human review is claimed.

\end{document}